\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,longtable,array,calc,etoolbox}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl,needspace}
\DeclareUrlCommand\filepath{\Urlmuskip=0mu\relax}
\DeclareUrlCommand\filepathu{\Urlmuskip=0mu\relax}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks
\title{Existence Classification of Ginzburg-Regular Potentials on Triangular Quivers}
\author{Akihito Nakamura}
\date{}
\newenvironment{definitionA}[1]{\par\medskip\noindent\textbf{Definition (#1).}\quad\ignorespaces}{\par\medskip}
\begin{document}
\maketitle
\subsection*{Abstract}\label{ux8981ux65e8}

We determine all triples of positive integers \((a,b,c)\) for which the quiver with three vertices \(0,1,2\), exactly \(a\) arrows from \(0\) to \(1\), \(b\) arrows from \(1\) to \(2\), \(c\) arrows from \(2\) to \(0\), and no other arrows admits a homogeneous cubic potential whose Ginzburg dg algebra has vanishing negative cohomology. Over any field, such a potential exists if and only if
\[
a^2+b^2+c^2-abc\leq 0
\quad\text{and}\quad
a^2+b^2+c^2-abc\neq -2.
\]
The case \((3,3,4)\) shows that Bocklandt's numerical necessary conditions are not sufficient for the existence of such a potential. For every admissible triple, we construct a single potential with integer coefficients whose Ginzburg dg algebra, after extension of scalars to any commutative ring \(R\), has vanishing negative cohomology and whose zeroth cohomology is a finite free \(R\)-module in each weight. Our proof combines numerical mutation, a geometric obstruction involving six points on a Segre variety, noncommutative Gröbner bases, Koszul filtrations, and inductive constructions with finite computational certificates verified by exact arithmetic. No restriction on the growth of the Jacobian algebra is imposed.

\tableofcontents
\clearpage

\section*{1. Introduction}\label{ux5e8fux8ad6}
\addcontentsline{toc}{section}{1. Introduction}

Quivers with potential provide a basic framework for constructing 3-Calabi--Yau (3-CY) algebras (\cite{Gin}). A quiver \(Q\) with a potential \(W\) on it determines a Jacobian algebra \(A_W\) and a Ginzburg dg algebra \(\Gamma_W\), the former being the zeroth cohomology of the latter. If all negative cohomology of the Ginzburg dg algebra vanishes, the natural map \(\Gamma_W\to A_W\) is a quasi-isomorphism. We call this property Ginzburg regularity (Section 2).

We focus on the shortest directed cycle in a quiver with neither loops nor oriented 2-cycles. Let \(Q(a,b,c)\) denote the triangular quiver

\[0\xrightarrow{a}1\xrightarrow{b}2\xrightarrow{c}0.\]

Homogeneous cubic potentials on this quiver can be represented by tensors in the three arrow spaces (Section 2.1). Moreover, mutation of triangular quivers gives rise to Markov-type numerical mutations of the arrow multiplicities (Section 3).

For homogeneous potentials of degree greater than two over the complex numbers, Ginzburg \cite[Cor. 5.4.3]{Gin} establishes an equivalence between acyclicity of the uncompleted Ginzburg dg algebra in positive homological degrees (negative cohomological degrees in our convention) and the 3-Calabi--Yau property of the Jacobian algebra in the sense of that paper. This result motivates the existence problem for regular potentials as a problem of realizing 3-Calabi--Yau Jacobian algebras on a given quiver.

In addition to the conditions in the usual definition of the bimodule CY property, the CY definition in \cite[Def. 3.2.3]{Gin} requires self-duality of the bimodule isomorphism. For friendly algebras (homologically smooth, finitely presented and coherent; \cite[Def. 3.5.1]{Gin}), this condition is a posteriori superfluous (\cite[Remark 3.2.8]{Gin}).

Our aim is to determine necessary and sufficient conditions, solely in terms of the arrow multiplicities, for a Ginzburg-regular homogeneous cubic potential to exist. In particular, we seek a classification without restrictions on the characteristic of the ground field or the growth of the Jacobian algebra, together with integral constructions independent of the ground field in all cases of existence. We occasionally abbreviate a type such as (3,3,4) as 334.

\phantomsection\label{stmt:1.1}\textbf{Theorem 1.1 (Existence classification).} Let \(a,b,c\) be positive integers, and put \(C=a^2+b^2+c^2-abc\). The following are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  There exist a field \(k\) and a Ginzburg-regular homogeneous cubic potential on \(Q(a,b,c)\) with coefficients in \(k\).
\item
  For every field \(k\), there exists a Ginzburg-regular homogeneous cubic potential on \(Q(a,b,c)\) with coefficients in \(k\).
\item
  \(C\leq0\) and \(C\ne-2\).
\item
  There exists a single homogeneous cubic potential \(W_{\mathbb Z}\) with integer coefficients such that, after extension of scalars to any commutative ring, the negative cohomology of the Ginzburg dg algebra vanishes and each homogeneous component of its zeroth cohomology in the path-length grading is finite free.
\end{enumerate}

The main theorem determines the existence of a Ginzburg-regular potential solely from the arrow multiplicities, without examining the coefficients of individual potentials. It imposes no assumption of finite Gelfand--Kirillov (GK) dimension and includes cases in which the Jacobian algebra grows exponentially (Section 1.1). Condition (4) requires existence in a stronger form than condition (2): it asserts not just existence over each field, but the existence of a single integral potential that remains regular after extension of scalars to any commutative ring and whose Jacobian algebra has finite free homogeneous components in the path-length grading. Moreover, universal nonexistence for type 334 shows that a Ginzburg-regular potential need not exist even when all three of Bocklandt's numerical necessary conditions (I1)--(I3) are satisfied (Section 4.8). The theorem classifies the existence of at least one regular example, rather than the locus of regularity in the coefficient space of potentials.

We use finite certificates in constructing some of our examples. A certificate in this paper is finite data whose prescribed finite verification conditions imply the desired conclusion by a general criterion proved in the text. We give the mathematical arguments that deduce regularity in all degrees from these conditions. The conclusions are not extrapolated from computations in finitely many degrees.

\subsection*{1.1. Relation to previous work}\label{ux5148ux884cux7814ux7a76ux3068ux306eux95a2ux4fc2}

We derive an identity corresponding to Bocklandt's matrix Hilbert series formula \cite[Thm. 4.6]{B} directly from Ginzburg regularity and use it to obtain necessary conditions. To construct regular examples, we use Lemma 6.1, which specializes the method of resolving critical pairs in \cite[Lemma 5.1]{B} to triangular quivers. The numerical mutations of the three arrow multiplicities are based on the Markov-type mutations of Beineke--Brüstle--Hille \cite[Thm. 1.2]{BBH}. We then use quiver-with-potential mutation due to Derksen--Weyman--Zelevinsky \cite{DWZ} and preservation of concentration of Ginzburg dg algebra cohomology in degree zero under mutation due to Keller--Yang \cite{KY} under the hypotheses of Proposition 3.2 to reduce the existence problem for regular potentials to numerically reduced types.

Gaddis--Rogalski \cite{GR} study the classification of types of graded twisted 3-CY algebras of polynomial growth. More precisely, under \cite[Hypothesis 1.4]{GR}, their nearly complete classification concerns algebras over an algebraically closed field of characteristic zero, of GK dimension 3, obtained from twisted superpotentials of degree 3 or 4 on connected quivers with two or three vertices. In particular, for triangular quivers over an algebraically closed field of characteristic zero, the existence of a cubic potential yielding a 3-Calabi--Yau Jacobian algebra of GK dimension 3 is equivalent to \(C=0\) (\cite[Prop. 2.4]{GR}; the construction establishing existence goes back to Iyama--Reiten \cite[\S~7]{IR}). This classification is thus already known. We study Ginzburg regularity of homogeneous cubic potentials on triangular quivers, without any restriction on the field or growth.

The distinction in growth is also apparent from our Hilbert matrix formula. Proposition 2.5 shows that for a regular example in this paper, \(A_W\) has GK dimension 3 if \(C=0\) and exponential growth if \(C<0\). Following the notation of that proposition, let \(t\) be the path-length Hilbert series variable, set \(s=t^3\), and let \(H_{00}\) denote the diagonal entry of the Hilbert matrix corresponding to vertex 0. Indeed, for \(C=0\) the common denominator of the Hilbert matrix is \((1-s)^3\), and the numerator of \(H_{00}\) does not vanish at \(s=1\). For \(C<0\), the polynomial \(1+(C-2)s+s^2\) has a simple root \(\rho\) in \((0,1)\), where the numerator of \(H_{00}\) equals \((b^2-C)\rho>0\), so the coefficients of \(H_{00}\) grow exponentially. This distinction agrees with the general growth criterion of \cite[Thm. 1.1(1)]{RRg}: for \(C\leq0\), all roots of the determinant of the matrix polynomial \(D(t)\) of Proposition 2.5 are roots of unity precisely when \(C=0\).

Moreover, the three coefficientwise nonnegativity conditions (I1)--(I3) of \cite[\S~4.3]{B} are not sufficient for cubic potentials on triangular quivers. Here (I3) is read with the sign of its last term corrected to plus, not as printed in \cite{B} (see the remark in Section 4.8). Indeed, type 334 satisfies all three conditions in every degree, and also (I3) as printed, but admits no regular potential by Theorem 4.1 (Section 4.8). This provides a counterexample to the computational expectation expressed in the paragraph following \cite[Remark 5.6]{B}, where Bocklandt explicitly states that no proof is given.

In a different direction, Chang--Tang \cite[Prop. 5.1, Rem. 5.2]{CT} study obstructions to finite-dimensionality (Jacobi-finiteness) of completed Jacobian algebras. For example, they show that no potential on \(Q(4,4,4)\) over any field is Jacobi-finite. This does not assert existence or nonexistence of Ginzburg-regular potentials. In contrast, the Jacobian algebra of any regular potential in this paper is infinite-dimensional: in the rational function \(H_{00}\) of Proposition 2.5, the numerator at \(s=1\) is \(b^2>0\) and the denominator vanishes. Hence it is not a polynomial, and the completed Jacobian algebra is also infinite-dimensional.

On the existence side, some types in our classification can be obtained from existing constructions. First, for types \(Q(d,d,d)\) with equal arrow multiplicities (called equigenerated types below), one can use Bocklandt's one-vertex construction. For the one-vertex quiver with \(d\geq3\) loops \(u_1,\ldots,u_d\), \cite[Lemma 5.2(1)]{B} gives the cubic potential
\[
 w=u_1u_2u_3+u_1u_3u_2+\sum_{j=4}^{d}u_1u_j^2.
\]
Here words are read in the order of traversal from left to right. Lift each term to a closed path with the same label sequence starting at each of the three vertices of \(Q(d,d,d)\), and sum their cyclic classes. The cyclic derivative with respect to a fixed arrow is the lift of the derivative with respect to the corresponding loop with the prescribed endpoints. Indeed, for each occurrence in each term, the starting vertex of a lift passing through the prescribed arrow is uniquely determined. With the order corresponding to \(u_1>u_2>\cdots>u_d\) in each direction, the leading words are lifts of the original \(u_2u_3,u_1u_3,u_1u_2,u_1u_j\) (\(j\geq4\)). Thus the unique overlap at each vertex is a lift of \(u_1u_2u_3\), no path of length four has all three consecutive quadratic subwords forbidden, and no forbidden word ends in an arrow labelled \(u_1\). By Lemma 6.1, we obtain an integral example valid in all characteristics for every equigenerated type with \(d\geq3\). This is a concrete consequence of the existing one-vertex construction.

Apart from the one-vertex construction, some existence results in this paper can also be derived using helices on elliptic curves. The construction of regular \(\mathbb Z\)-indexed algebras from elliptic helices originating with Bondal--Polishchuk \cite{BP} has been developed by Chan--Nyman \cite{CN,CN26}, including examples of exponential growth (see \cite[Prop. 5.7, \S~10]{CN26}). Here \(\mathbb Z\) denotes the set of integer indices of the algebra's components, not the coefficient ring. To apply this theory to our setting, consider the quadratic dual of the quadratic cover associated with an elliptic helix, which is a Koszul Frobenius \(\mathbb Z\)-indexed algebra of index 3 (\cite[Thm. 7.4]{BP}, \cite[Thm. 5.4 and its proof]{CN}). Fold it using the 3-periodicity isomorphisms defined by the fixed Frobenius pairings (\cite[\S~5]{BP}). Write \(\mathcal B\) for this Frobenius \(\mathbb Z\)-indexed algebra, and let \(\mathcal B_{ij}\) denote its component from vertex \(i\) to vertex \(j\). Fix isomorphisms \(\lambda_i:\mathcal B_{i,i+3}\xrightarrow{\sim}k\) for all \(i\). The periodicity isomorphism \(\sigma:\mathcal B_{ij}\xrightarrow{\sim}\mathcal B_{i+3,j+3}\) is characterized, for \(x\in\mathcal B_{ij}\) and \(y\in\mathcal B_{j,i+3}\), by
\[
 \lambda_j(\sigma(x)y)=\lambda_i(yx).
\]
Nondegeneracy of the Frobenius pairings and associativity imply that \(\sigma\) is multiplicative, and on the top components \(\lambda_{i+3}\circ\sigma=\lambda_i\). Thus multiplication after identifying vertices modulo 3 and retaining degrees is independent of the choice of representatives, yielding a finite-dimensional algebra in degrees 0 through 3. The sum of the \(\lambda_i\) on the degree-three components, extended by zero on other degrees, gives a symmetric nondegenerate trace. Regard the trilinear form given by this trace on triple products of degree-one elements as a potential \(W\) on the dual arrow spaces. Cyclic compatibility of multiplication and nondegeneracy of the pairings identify this algebra with \(E_W\) of Section 5.1 (or its opposite, depending on the multiplication convention). The bar complex with fixed starting vertex and fixed total degree identifies with the corresponding complex before folding by uniquely lifting the vertices to integers; hence Koszulity is preserved. Proposition 5.1 shows that \(W\) is Ginzburg regular. Thus, for example, existence on \(Q(d,d,d)\) for odd \(d\geq5\) over an algebraically closed field of characteristic zero follows from \cite[Thm. 1.3]{CN}. The same construction applies to nonequigenerated examples obtained from the general constructions of \cite[Prop. 1.3, \S~10]{CN26} (for example, \(Q(12,12,24)\) and \(Q(13,19,21)\)).

Type (3,4,5) over an algebraically closed field of characteristic zero is also a consequence of this general theory. Start with three line bundles of degrees \(-3,0,4\) on an elliptic curve; the three consecutive Hom dimensions are \(3,4,5\) (\cite[Eq. (5-2)]{CN26}). Let \(\Delta_i\) be the 3-periodic sequence \(\Delta_1=3,\Delta_2=4,\Delta_3=5\), and define integer sequences by \(r_0=r_1=r_2=1\), \(r_{i+3}=r_i-\Delta_{i+1}r_{i+1}+\Delta_i r_{i+2}\), and \(s_i=\Delta_{i+1}r_{i+1}-r_i\) (\cite[Eq. (5-3), \S~10]{CN26}). The characteristic polynomial of the three-step operator is \((t-1)(t^2-12t+1)\); hence first differences of each residue-class subsequence of \(r_i,s_i\) satisfy \(u_{n+1}=12u_n-u_{n-1}\). Each subsequence contains three consecutive terms with a positive middle term smaller than both neighbors: for \(r_i\) these are \((9,1,3),(6,1,6),(2,1,10)\), and for \(s_i\) they are \((9,2,15),(21,2,3),(22,3,14)\). Thus the magnitudes of the outward differences increase in both directions and all terms are positive. The two-sided numerical criterion of \cite[\S~10]{CN26} (applying \cite[Thm. 7.14]{CN} in both directions) gives an elliptic helix to which the preceding folding applies. The integral certificate in Section 8.1 is a different construction valid uniformly in all characteristics.

On the other hand, a stable bundle on an elliptic curve has coprime rank and degree (\cite[opening of \S~6 and Prop. 6.2]{CN}, which attributes this fact to Atiyah's classification). For the pairwise determinants of three primitive integer vectors, if an integer \(m>1\) divides two, it divides the third (the vector common to the two pairs is unimodular over \(\mathbb Z/m\mathbb Z\)). For consecutive Hom dimensions \(a,b,c\), the three determinants are, up to sign, \(a,b,ab-c\) (\cite[Eq. (5-2)]{CN26}). Thus this construction requires \(\gcd(a,b)=\gcd(b,c)=\gcd(c,a)\), and in particular cannot give type (3,4,6). Moreover, \(\gcd(a,ab-c)=\gcd(a,c)\) and \(\gcd(b,ab-c)=\gcd(b,c)\), so this condition is preserved by permutations and numerical mutation. Hence starting from this stable-bundle construction and using the mutations of Proposition 3.2 still cannot reach type (3,4,6). We do not use this theory in constructing our integral examples valid for all admissible types and all characteristics.

We next describe the relation of our proof methods to existing general theory. Our Koszul filtration criterion is based on the theory of Piontkovski \cite{P}, and the noncommutative Gröbner basis criterion uses Bergman's Diamond Lemma \cite[Thm. 1.2]{D}. Bigraded Koszul duality for cubic potentials has a precedent in Li \cite[\S~2.4, Prop. 2.3]{Li}.

On the other hand, the nonexistence proof in Section 4 uses a six-point configuration obtained from a general linear section of the Segre variety and its linear relation. Write the rank-one tensor representatives of the points as \(\xi_i\otimes\eta_i\). The normalization in Section 4.2 gives the relation \(\sum_{i=1}^6\xi_i\otimes\eta_i=0\), which says that the coordinate matrix of the six projected points in one factor times the transpose of the corresponding matrix in the other factor is zero. This is related to the matrix description of the classical Gale correspondence (\cite[Introduction, Def. 1.1]{EP}).

Against this background, the main contributions of this paper are universal nonexistence for type (3,3,4) (\(C=-2\)) in arbitrary characteristic; a complete existence classification over any field; and the construction, for every admissible type, including type (3,4,6) and the bridge families, of a single integral potential valid after extension of scalars to any commutative ring.

\subsection*{1.2. Organization of the proof}\label{ux8a3cux660eux306eux69cbux6210}

Section 2 gives the definitions and the Hilbert matrix formula. Section 3 establishes the numerical necessary conditions and reduces the problem by mutation to types satisfying \(3\leq a\leq b\leq c,\ 2c\leq ab\). Section 4 shows that among these types, type 334 admits no regular example. Section 5 introduces a finite-dimensional algebra and common criteria for regularity. For sufficiency, Section 6 gives general constructions using quadratic Gröbner bases, Section 7 treats the remaining infinite families by bridge extensions, and Section 8 constructs regular examples for the two boundary types 345 and 346. Section 9 shows that these constructions cover all admissible types and proves \hyperref[stmt:1.1]{Theorem 1.1}. Section 10 specifies the finite certificates and verification procedures.

\section*{2. Definitions and the Hilbert matrix}\label{ux5b9aux7fa9ux3068-hilbert-ux884cux5217}
\addcontentsline{toc}{section}{2. Definitions and the Hilbert matrix}

\subsection*{2.1. Quivers, potentials, and Ginzburg dg algebras}\label{ux7b99ux30ddux30c6ux30f3ux30b7ux30e3ux30ebginzburg-dg-ux4ee3ux6570}

Let \(k\) be a commutative ring with identity, and let \(a,b,c\) be positive integers. Ring homomorphisms are assumed to preserve the identity. Set \(Q=Q(a,b,c)\), and write the free \(k\)-modules spanned by the arrows along the three edges as \(X=k^a\) (\(0\to1\)), \(Y=k^b\) (\(1\to2\)), and \(Z=k^c\) (\(2\to0\)). Denote their basis arrows by \(x_i,y_j,z_l\), respectively; the indices distinguish basis elements, and numbering starts at either 0 or 1 depending on the construction. We use the composition convention for path multiplication. Thus, for \(u:i\to j\) and \(v:j\to l\), we set \(vu=v\circ u:i\to l\), and noncomposable products are zero. Put \(S=\bigoplus_i ke_i\), and let \(V=X\oplus Y\oplus Z\) be the \(S\)-bimodule of arrows. For \(u:i\to j\) we have \(e_jue_i=u\), and \(kQ=T_S(V)\). For an arrow \(u\), denote its source and target by \(s(u),t(u)\), respectively. Let \([kQ,kQ]\) be the \(k\)-submodule spanned by commutators. Define the space of homogeneous cubic potentials by
\[\operatorname{Pot}_3(Q)=(kQ/[kQ,kQ])_3\]
A nonclosed path is a commutator with a vertex idempotent, and the difference of cyclic rotations of a closed path is a commutator. Conversely, commutators of paths are linear combinations of nonclosed paths and differences of cyclic rotations. Thus the cyclic rotation classes of closed paths form a basis of the cyclic quotient. Every cyclic rotation class of length 3 in a triangular quiver contains precisely one path starting at vertex 0. Multiplication therefore induces an isomorphism of \(k\)-modules
\[ Z\otimes_k Y\otimes_k X\xrightarrow{\sim}\operatorname{Pot}_3(Q),\qquad z\otimes y\otimes x\longmapsto [zyx]\]
Via this isomorphism, a homogeneous cubic potential is written as

\[W=\sum_{i,j,l}T_{ijl}z_l y_j x_i\in Z\otimes_k Y\otimes_k X\]

Define the coefficient tensor by \(T(W)=\sum_{i,j,l}T_{ijl}x_i\otimes y_j\otimes z_l\in X\otimes_k Y\otimes_k Z\). It is obtained from \(W\) by the natural isomorphism of \(k\)-modules \(z\otimes y\otimes x\mapsto x\otimes y\otimes z\). The cyclic derivative \(\partial_u W\) is obtained by rotating each cyclic path, for each occurrence of the arrow \(u\), so that the arrow is at the right end, deleting it, and summing the resulting paths with their coefficients. For example,
\[\partial_{x_i}W=\sum_{j,l}T_{ijl}z_l y_j,\quad \partial_{y_j}W=\sum_{i,l}T_{ijl}x_i z_l,\quad \partial_{z_l}W=\sum_{i,j}T_{ijl}y_j x_i.\]
Define the Jacobian algebra by \(A_W=kQ/(\partial_u W:u\in Q_1)\). Since the cyclic derivatives are homogeneous with respect to path length, \(A_W\) has a natural \(\mathbb Z_{\geq0}\)-grading by path length.

Following Ginzburg's construction \cite[\S~5.2, (5.2.1)--(5.2.2)]{Gin} (see also \cite[\S~2.6]{KY} for the quiver conventions), we define a differential directly on the path algebra over the commutative ring \(k\).

Let \(\widetilde Q\) be the quiver obtained from \(Q\) by adjoining a new reverse arrow \(u^*:t(u)\to s(u)\) for each \(u\in Q_1\) and a new loop \(t_i:i\to i\) at each vertex \(i\in Q_0\). The underlying graded algebra of the Ginzburg dg algebra \(\Gamma_W\) is the path algebra \(k\widetilde Q\) with the cohomological grading specified below. In addition to the cohomological grading, we introduce an auxiliary grading, called the weight grading. The cohomological degrees and weights of the generators are

\[\begin{gathered}
(|u|,|u^*|,|t_i|)=(0,-1,-2),\\
(\mathrm{wt}(u),\mathrm{wt}(u^*),\mathrm{wt}(t_i))=(1,2,3)
\end{gathered}\]

The cohomological degree and weight of each vertex idempotent are both zero, and both gradings extend additively to products. Write \(\ell(p)\) for the length of a path \(p\) in \(\widetilde Q\). Each arrow has length one, and \(\mathrm{wt}(p)=\ell(p)-|p|\). The differential is defined by the Leibniz rule and the formulas

\[\begin{gathered}
du=0,\qquad du^*=\partial_u W,\\
dt_i=\sum_{t(u)=i}uu^*-\sum_{s(u)=i}u^*u
\end{gathered}\]

The cyclic derivative identity \(\sum_u[u,\partial_uW]=0\) (ordinary arrows have degree zero) gives \(d^2=0\). Indeed, \(d^2(t_i)=e_i\bigl(\sum_u[u,\partial_uW]\bigr)e_i=0\), and the square of the differential on ordinary and reverse arrows is also clearly zero. The differential preserves weight. We have \(H^0(\Gamma_W)=A_W\), and the induced weight grading on \(A_W\) agrees with its path-length grading.

We denote the component of weight \(n\), source \(i\), and target \(j\) by \((A_W)_{n,ij}=e_j(A_W)_ne_i\), and use the same indexing convention for \(\Gamma_W\) and its cohomology.

\phantomsection\label{stmt:2.1}\textbf{Definition 2.1.} A potential \(W\) is called Ginzburg regular if \(H^j(\Gamma_W)=0\) for every \(j<0\).

Ginzburg regularity is equivalent to the natural dg algebra map \(\Gamma_W\to A_W\) being a quasi-isomorphism.

\phantomsection\label{stmt:2.2}\textbf{Lemma 2.2.} If \(k\) is a field and \(K/k\) is a field extension, then cohomology in each fixed weight commutes with extension of scalars, and Ginzburg regularity of \(W\) is equivalent before and after extension of scalars. Moreover, over any commutative ring \(k\), Ginzburg regularity is equivalent for the uncompleted algebra and its completion with respect to \(J=(\widetilde Q_1)\subseteq k\widetilde Q\), the two-sided ideal generated by all arrows of the enlarged quiver.

\emph{Proof.} Let \(W_K\) denote the extension of scalars of \(W\) to \(K\). In each weight \(q\geq0\), the definitions of the generators and differential give a natural isomorphism of complexes \((\Gamma_{W_K})_q\cong(\Gamma_W)_q\otimes_k K\). Since \(K\) is flat over \(k\), for every \(j\in\mathbb Z\) we have
\[H^j(\Gamma_W)_q\otimes_k K\cong H^j(\Gamma_{W_K})_q.\]
Moreover, \(K\) is faithfully flat over \(k\), so \(H^j(\Gamma_W)_q=0\iff H^j(\Gamma_{W_K})_q=0\), and regularity is equivalent before and after extension of scalars.

Now let \(k\) be any commutative ring. For a path \(p\) in \(\widetilde Q\),
\[\ell(p)\leq\mathrm{wt}(p)\leq3\ell(p).\]
With the weight filtration \(F^n\Gamma_W=\bigoplus_{q\geq n}(\Gamma_W)_q\), we have \(F^{3n}\Gamma_W\subseteq J^n\subseteq F^n\Gamma_W\), so the two filtrations are cofinal. The differential preserves weight and does not decrease path length. Thus the \(J\)-adic completion \(\widehat\Gamma_W\), taken degreewise in the cohomological grading, gives the following decompositions of complexes:
\[\Gamma_W=\bigoplus_{q\geq0}(\Gamma_W)_q,\qquad \widehat\Gamma_W\cong\prod_{q\geq0}(\Gamma_W)_q.\]
Since direct sums and products are exact in the category of \(k\)-modules, for every \(j\in\mathbb Z\) we have
\[\begin{gathered}
H^j(\Gamma_W)\cong\bigoplus_{q\geq0}H^j(\Gamma_W)_q,\\
H^j(\widehat\Gamma_W)\cong\prod_{q\geq0}H^j(\Gamma_W)_q.
\end{gathered}\]
Hence Ginzburg regularity is equivalent for the two versions.\hfill\ensuremath{\square}

For a finite free \(k\)-module \(U\), denote its dual by \(U^\vee=\operatorname{Hom}_k(U,k)\). For \(W\), define the three flattenings by cyclic differentiation:
\[\begin{gathered}
X^\vee\longrightarrow Z\otimes_k Y,\quad x_i^\vee\longmapsto\partial_{x_i}W,\\
Y^\vee\longrightarrow X\otimes_k Z,\quad y_j^\vee\longmapsto\partial_{y_j}W,\\
Z^\vee\longrightarrow Y\otimes_k X,\quad z_l^\vee\longmapsto\partial_{z_l}W
\end{gathered}\]
Here the maps are specified on the dual bases. For instance, the third map is contraction of the coefficient tensor in the \(Z\)-direction, written in the order of path composition.

\phantomsection\label{stmt:2.3}\textbf{Lemma 2.3.} If \(W\) is Ginzburg regular, then all three flattenings are injective.

\emph{Proof.} Let \(X^*,Y^*,Z^*\) be the free \(k\)-modules spanned by the reverse arrows \(x_i^*,y_j^*,z_l^*\), respectively. Under the isomorphisms \(X^\vee\cong X^*\), \(Y^\vee\cong Y^*\), \(Z^\vee\cong Z^*\) sending the dual basis vectors to the corresponding reverse arrows, and the isomorphisms from tensor products to paths given by path multiplication (for example, \(Z\otimes_k Y\cong e_0(\Gamma_W)^0_2e_1\)), the three flattenings \(f_X,f_Y,f_Z\) agree with the restrictions of the differential to \(X^*,Y^*,Z^*\), respectively.

The only paths of weight 2 and cohomological degree $-1$ are reverse arrows, and there are no paths of weight 2 and cohomological degree $-2$ (a vertex loop has weight 3, and two reverse arrows have total weight 4). Thus \((\Gamma_W)^{-1}_2=X^*\oplus Y^*\oplus Z^*\) and \((\Gamma_W)^{-2}_2=0\). Since the differential preserves weight and endpoints, we have
\[H^{-1}(\Gamma_W)_2\cong\ker f_X\oplus\ker f_Y\oplus\ker f_Z.\]
By Ginzburg regularity the left-hand side is zero, so each flattening is injective.\hfill\ensuremath{\square}

A potential for which the three flattenings are injective is called concise. The above isomorphism shows that \(W\) is concise if and only if \(H^{-1}(\Gamma_W)_2=0\).

\phantomsection\label{stmt:2.4}\textbf{Lemma 2.4 (Reversal).} Let \(\bar W\) be the potential on the quiver with all arrows reversed that is obtained from \(W\) by reversing the order of every cyclic word. Ginzburg regularity of \(W\) is equivalent to Ginzburg regularity of \(\bar W\). In particular, the existence of a Ginzburg-regular homogeneous cubic potential on \(Q(a,b,c)\) is invariant under any permutation of \(a,b,c\).

\emph{Proof.} Write \(\bar u,\bar u^*,\bar t_i\) for the ordinary arrows, reverse arrows, and loops of the reversed quiver, respectively, and \(\bar W\) for the reversed potential. Set \(\rho(u)=\bar u,\ \rho(u^*)=\bar u^*,\ \rho(t_i)=-\bar t_i\) and extend to homogeneous elements by \(\rho(ab)=(-1)^{|a||b|}\rho(b)\rho(a)\). This is a graded anti-isomorphism fixing vertices and interchanging endpoints; reversing twice gives the identity. Compatibility with the differential is immediate for ordinary arrows, and for reverse arrows it follows because cyclic differentiation commutes with word reversal. For loops,

\[\rho(dt_i)=\sum_{t(u)=i}\bar u^*\bar u-\sum_{s(u)=i}\bar u\bar u^*=-d\bar t_i=d\rho(t_i).\]

For homogeneous \(a,b\), set \(p=|a|,q=|b|\) and assume compatibility with the differential for the two factors. Then

\[\rho(d(ab))=(-1)^{pq}\bigl((-1)^q\rho(b)d\rho(a)+d\rho(b)\rho(a)\bigr)=d\rho(ab).\]

Thus the identity holds for all words, and \(\Gamma_W^{\mathrm{op,gr}}\simeq\Gamma_{\bar W}\) is an isomorphism of dg algebras. Here the multiplication in the graded opposite algebra is \(a\cdot_{\mathrm{op}}b=(-1)^{|a||b|}ba\). All signs are identities over the integers and remain valid in characteristic 2. Cyclic relabeling of the vertices gives \(Q(a,b,c)\cong Q(b,c,a)\), and the quiver with all arrows reversed is isomorphic to \(Q(c,b,a)\) after relabeling the vertices. Transporting a potential along a quiver isomorphism induces an isomorphism of Ginzburg dg algebras. Since cyclic permutation and reversal of the triple generate the symmetric group \(\mathfrak S_3\), existence is invariant under arbitrary permutations.\hfill\ensuremath{\square}

\subsection*{2.2. The Hilbert matrix}\label{hilbert-ux884cux5217}

Unless otherwise specified, from now on \(k\) denotes an arbitrary field, with no restriction on its characteristic and no assumption that it is algebraically closed. When considering potentials with integer coefficients or extension of scalars to general commutative rings, we specify the ground ring explicitly. Let \(W\) be a homogeneous cubic potential on \(Q(a,b,c)\).

Define the adjacency matrix and the matrix polynomial by

\[M=\begin{pmatrix}0&a&0\\0&0&b\\c&0&0\end{pmatrix},\qquad D(t)=I-Mt+M^{\mathsf T}t^2-It^3\]

For a nonnegatively graded \(S\)-bimodule \(U\) with finite-dimensional homogeneous components, define its matrix Hilbert series (hereafter, Hilbert matrix) by
\[H_U(t)_{ij}=\sum_{n\geq0}\dim_k(e_j U_ne_i)t^n\]
(rows index sources and columns index targets). In particular, write \(H=H_{A_W}\). For another such bimodule \(V\), the natural graded isomorphism
\[e_j(U\otimes_S V)e_i\cong\bigoplus_{\ell\in Q_0}(e_j Ue_\ell)\otimes_k(e_\ell Ve_i)\]
gives, with this indexing convention,
\[H_{U\otimes_S V}(t)=H_V(t)H_U(t).\]

Let \(K_{q,ij}^\bullet=e_j(\Gamma_W^\bullet)_qe_i\) be the complex of fixed weight and endpoints. In this section, we call the matrix whose entries are the generating series of their Euler characteristics the Euler matrix, defined by
\[\begin{gathered}
F(t)_{ij}=\sum_{q\geq0}\chi(K_{q,ij}^\bullet)t^q,\\
\chi(K_{q,ij}^\bullet)=\sum_{d\in\mathbb Z}(-1)^d\dim_k K_{q,ij}^d.
\end{gathered}\]
Each fixed-weight complex is finite-dimensional, and the coefficients are counted as integers.

\phantomsection\label{stmt:2.5}\textbf{Proposition 2.5.} If \(W\) is Ginzburg regular, then \(H=D(t)^{-1}\). For \(s=t^3\) and \(C=a^2+b^2+c^2-abc\), we have \(\Delta(s)=\det D(t)=(1-s)(1+(C-2)s+s^2)\), and representative entries of the inverse matrix are

\[\begin{gathered}
H_{00}=\frac{1+(b^2-2)s+s^2}{\Delta(s)},\\
H_{01}=\frac{t(a+(bc-a)s)}{\Delta(s)},\qquad H_{02}=\frac{t^2(ab-c+cs)}{\Delta(s)}.
\end{gathered}\]

\emph{Proof.} The signed weight matrices of ordinary arrows, reverse arrows, and loops are \(Mt,-M^{\mathsf T}t^2,It^3\), respectively, with the weight as exponent and the parity of the cohomological degree determining the sign. The signed weight matrix of free paths of length \(r\) is \((Mt-M^{\mathsf T}t^2+It^3)^r\). Hence, independently of regularity, the following identity of formal power series holds:
\[F(t)=\sum_{r\geq0}(Mt-M^{\mathsf T}t^2+It^3)^r=D(t)^{-1}.\]
Under regularity the Euler--Poincaré formula gives \(\chi(K_{q,ij}^\bullet)=\dim_k H^0(K_{q,ij}^\bullet)\). The isomorphism between zeroth cohomology and \(A_W\) preserves weight and endpoints, and in cohomological degree zero the weight agrees with ordinary path length. Thus \(H^0(K_{q,ij}^\bullet)\cong e_j A_{W,q}e_i\), and
\[\begin{aligned}
F(t)_{ij}&=\sum_{q\geq0}\dim_k H^0(K_{q,ij}^\bullet)t^q\\
&=\sum_{q\geq0}\dim_k(e_j A_{W,q}e_i)t^q=H_{A_W}(t)_{ij}.
\end{aligned}\]
The remaining identities follow by computing the determinant and cofactors.\hfill\ensuremath{\square}

This formula corresponds to the formulas of \cite[Thm. 4.6]{B} for graded 3-Calabi--Yau algebras over the complex numbers and \cite[Thm. 1.3(1), Prop. 8.2]{RRg} for locally finite graded elementary twisted 3-CY algebras over arbitrary fields. Here it is deduced directly from Ginzburg regularity over an arbitrary field, using the Euler characteristic in each fixed weight, without passing through the 3-CY property.

\section*{3. Numerical necessary conditions and mutation}\label{ux6570ux5024ux7684ux5fc5ux8981ux6761ux4ef6ux3068ux5909ux7570}
\addcontentsline{toc}{section}{3. Numerical necessary conditions and mutation}

The transformation $(a,b,c)\mapsto(a,b,ab-c)$ and its analogues obtained by permuting the components are called numerical mutations. Numerical descent uses such mutations within the positive integers to decrease the sum of the components.

\subsection*{3.1. Numerical necessary conditions}\label{ux6570ux5024ux7684ux5fc5ux8981ux6761ux4ef6}

\phantomsection\label{stmt:3.1}\textbf{Proposition 3.1.} Let \(k\) be an arbitrary field, and let \(W\) be a homogeneous cubic potential on \(Q(a,b,c)\) with coefficients in \(k\). If \(W\) is Ginzburg regular, then \(C=a^2+b^2+c^2-abc\leq0\).

\emph{Proof.} We first determine the possible types under the assumption \(C\geq4\), and then exclude them. Finally we treat the case \(0<C<4\).

\textbf{(i) Constraints from the Hilbert series.} By \hyperref[stmt:2.5]{Proposition 2.5}, the diagonal entry can be written as follows.

\[H_{00}=\frac{1+(b^2-2)s+s^2}{\Delta(s)}=\frac1{1-s}+\frac{(b^2-C)s}{(1-s)(1+(C-2)s+s^2)}.\]

Suppose \(C\geq4\) and put \(L=C-2\geq2\). Expanding

\[\frac{1}{1+Ls+s^2}=\sum_{n\geq0}(-1)^nu_ns^n\]

gives \(u_0=1,u_1=L,u_n=Lu_{n-1}-u_{n-2}\). From \(u_1-u_0\geq1\) and

\[u_n-u_{n-1}=(L-2)u_{n-1}+(u_{n-1}-u_{n-2})\]

we obtain \(u_n-u_{n-1}\geq1\) and \(u_n>0\) by induction. Put \(v_n=\sum_{j=0}^n(-1)^ju_j\). Pairing adjacent terms gives \(v_{2r}\geq 1+r\) and \(v_{2r+1}\leq-(r+1)\). Thus the absolute values of both subsequences are unbounded.

For \(n\geq1\), we have \([s^n]H_{00}=1+(b^2-C)v_{n-1}\). If \(b^2-C\ne0\), some coefficient is negative, contradicting regularity. In \(H_{11},H_{22}\), the quantity \(b^2\) is replaced by \(c^2,a^2\), respectively. Using all three diagonal entries gives \(a^2=b^2=c^2=C\). Setting \(a=b=c=d\) gives \(d^2=3d^2-d^3\) and hence \(d=2\).

\textbf{(ii) Exclusion of type \((2,2,2)\).} By Lemma 2.2 we pass to an algebraic closure. Contract the coefficient tensor against the basis \(x_0^\vee,x_1^\vee\) of \(X^\vee\) dual to \(x_0,x_1\) and express the resulting two tensors in \(Z\otimes Y\) in path-composition order, and identify them with the matrices \(A=(T_{0jl})_{l,j}, B=(T_{1jl})_{l,j}\). That is,
\[
W=\sum_{j,l=0}^1 z_l y_j(A_{lj}x_0+B_{lj}x_1).
\]
Changes of bases in the arrow spaces induce graded isomorphisms of the path algebras. Since the relation spaces spanned by the cyclic derivatives are the images of the contraction maps, the Jacobian ideals correspond under these isomorphisms. Thus changes of bases preserve the dimensions of all weight and endpoint components of the Jacobian algebra.

Suppose that \(A\) is invertible and \(A^{-1}B\) has two distinct eigenvalues \(\lambda_0,\lambda_1\). By common left and right matrix transformations arising from changes of bases in \(Y,Z\), the pair \((A,B)\) can be transformed into \((I,A^{-1}B)\) and then into \((I,\operatorname{diag}(\lambda_0,\lambda_1))\). Thus, writing \(y_i,z_i\) again for the new bases, we have \(W=\sum_{i=0}^1 z_i y_i(x_0+\lambda_i x_1)\). Since \(\lambda_0\ne\lambda_1\), the vectors \(x_0+\lambda_0x_1,x_0+\lambda_1x_1\) form a basis of \(X\). Denoting them again by \(x_0,x_1\), we obtain \(W=z_0y_0x_0+z_1y_1x_1\). These conditions define a nonempty Zariski open set, as witnessed by \((I,\operatorname{diag}(0,1))\). The only openness conditions used here are the nonvanishing of the determinant and the discriminant of a quadratic polynomial (the square of the difference of its roots, also in characteristic 2), after clearing denominators.

For this normal form, the Jacobian ideal is generated by \(y_i x_i,z_i y_i,x_i z_i\) (\(i=0,1\)). Thus the quotient space of closed paths of length 3 at vertex 0 is two-dimensional, with basis given by the residue classes of \(z_0y_1x_0,z_1y_0x_1\).

The lower bound of 2 holds for arbitrary tensors as well. Indeed, the space of free closed paths of length 3 at vertex 0 has dimension 8, and its relation subspace is spanned by \((\partial_{x_i}W)x_j,z_i(\partial_{z_j}W)\) (\(i,j=0,1\)). The entries of the relation matrix with these columns are linear in the entries of the coefficient tensor. Its rank is 6 on the above nonempty open set, so all its \(7\times7\) minors vanish there and hence vanish as polynomials (over an infinite field, a product of nonzero polynomials has a nonzero evaluation). Thus for every tensor the rank is at most 6, and the quotient has dimension at least 2. Rank is unchanged by field extension. On the other hand, under the assumption of regularity, Proposition 2.5 gives dimension 1, a contradiction. This excludes the case \(C\geq4\).

\textbf{(iii) The case \(0<C<4\).} First we show, using only numerical mutations, that if positive integers \(a,b,c\) satisfy \(0<C<4\), then \((a,b,c)=(1,1,1)\). Arrange the entries in nondecreasing order. For \(a=1\), the identity \(C=1+(b-c)^2+bc\) leaves only (1,1,1), while for \(a=2\) we have \(C\geq4\). If \(a\geq3,\ 2c\leq ab\), then \(c(c-ab)\leq b(b-ab)\) (\(\text{difference}=(c-b)(c+b-ab)\leq0\)), so \(C\leq a^2-(a-2)b^2\leq a^2(3-a)\leq0\), a contradiction. If \(2c>ab\), then \(c'=ab-c=(a^2+b^2-C)/c>0\) and \(c'<c\), while $C$ is unchanged. Rearranging the entries in nondecreasing order after each mutation, the process reaches (1,1,1) in finitely many steps because the sum strictly decreases. Each numerical mutation is an involution, however, and mutating any entry of this type gives zero. Thus this type has no neighbor in the positive-integer region, and the initial type was already (1,1,1). If \(W\ne0\), all paths of length at least 2 vanish in \(A_W\). Under the assumption of regularity, however, Proposition 2.5 gives coefficient 1 at \(t^4\) in \(H_{01}\), a contradiction. If \(W=0\), negative cohomology is nonzero in weight 2. Thus $C\leq0$.\hfill\ensuremath{\square}

\subsection*{3.2. Preservation under mutation}\label{ux5909ux7570ux306eux4fddux5b58ux6027}

\phantomsection\label{stmt:3.2}\textbf{Proposition 3.2.} Let \(k\) be an arbitrary field. For a mutation \((a,b,c)\mapsto(a,b,ab-c)\) that keeps all entries positive integers, the existence of a Ginzburg-regular homogeneous cubic potential with coefficients in \(k\) is equivalent before and after mutation. Mutation also preserves the existence of a single homogeneous cubic potential with integer coefficients that is Ginzburg regular after extension of scalars to every field.

\emph{Proof.} Quiver-with-potential mutation is due to \cite{DWZ}, and preservation of regularity for completed Ginzburg dg algebras follows from \cite[Thm. 6.2]{KY}. Preservation of cubic homogeneity under mutation of triangular quivers also appears in \cite[proof of Prop. 2.4]{GR}. Below we verify the hypotheses of the Keller--Yang theorem and show that cubic homogeneity and the existence of an integral regular example are preserved. \par\noindent\textbf{(a) Hypotheses of Keller--Yang.} By \hyperref[stmt:2.2]{Lemma 2.2} we pass to the completed version. We mutate at vertex 1. The conditions of \cite[\S~2.4]{KY}---(c1) the quiver has no loops; (c2) no 2-cycle is incident to the mutation vertex; (c3) no cyclic word in the chosen expression of the potential begins and ends at the mutation vertex---are satisfied because of the shape of the triangular quiver and because each cyclic representative is chosen to start at vertex 0. Since the potential is homogeneous cubic, its cyclic derivatives consist only of paths of length two, so it is reduced (all cyclic derivatives belong to the square of the arrow ideal of the completed path algebra). There are no loops at the mutation vertex, so the sphericity condition of \cite[Thm. 6.2]{KY} is also satisfied. The cited theorem holds over an arbitrary field and does not require the Jacobian algebra to be finite-dimensional.

\noindent\textbf{(b) Premutation and splitting off the trivial part.} By \hyperref[stmt:2.3]{Lemma 2.3}, the map \(m_W:Z^\vee\to Y\otimes X\) is injective. Identify each composite arrow \([y_j x_i]\) in the premutation (mutation of the quiver with potential before reduction) with \(y_j\otimes x_i\). Denote the ordinary arrows reversed by mutation by \(y_j^\vee,x_i^\vee\). These are new ordinary arrows, not the degree $-1$ reverse arrows of the Ginzburg dg algebra. Up to cyclic equivalence, the premutated potential is
\[\widetilde W=\sum_{i,j,l}T_{ijl}z_l[y_jx_i]+\sum_{i,j}x_i^\vee y_j^\vee[y_jx_i].\]
For \(R=\operatorname{im}m_W\), take the basis \(r_l=m_W(z_l^\vee)\) and a basis \(u_s\) of a complement \(U'\) with \(Y\otimes X=R\oplus U'\). Expanding each composite arrow in this basis, the quadratic part becomes \(\sum_l z_lr_l\); collecting the cubic part by basis arrows gives
\[\widetilde W=\sum_l z_lr_l+\sum_l P_lr_l+\sum_s Q_su_s.\]
Here \(P_l,Q_s\) are quadratic expressions in the reversed ordinary arrows and do not involve any old arrows \(z_l\). The paths \(z_l\) and \(P_l\) have the same endpoints. Consider the automorphism of the completed path algebra given by \(z_l\mapsto z_l+P_l\), fixing the other arrows and the vertex idempotents. Since \(P_l\) contains no old arrows, its inverse is given by \(z_l\mapsto z_l-P_l\). This automorphism is a right-equivalence taking \(\sum_l z_lr_l+\sum_s Q_su_s\) to \(\widetilde W\). In the new coordinates \(\widetilde z_l=z_l+P_l\), the trivial quadratic part \(\sum_l\widetilde z_lr_l\) splits off. Right-equivalences induce isomorphisms of completed Ginzburg dg algebras \cite[Lem. 2.9]{KY}. The morphism removing the trivial direct summand is a quasi-isomorphism \cite[Lem. 2.10]{KY}. Splitting and reduction are carried out in the completed setting (the substitution is not homogeneous with respect to ordinary path length). \par\noindent\textbf{(c) Reduced potential and change of type.} Let \(q:Y\otimes X\to U=(Y\otimes X)/R\) be the quotient map. Its restriction \(q|_{U'}:U'\xrightarrow{\sim}U\) is an isomorphism. Identifying the remaining composite arrow space with \(U\) via this isomorphism, the \(R\)-components disappear, and the reduced potential \(\sum_s Q_su_s\) becomes

\[W'=\sum_{i,j}x_i^\vee y_j^\vee q(y_j\otimes x_i)\]

The mutated quiver is \(0\to2\to1\to0\), with arrow multiplicities \((ab-c,b,a)\) in cyclic order. Relabeling vertices \(0,2,1\) as \(0,1,2\), respectively, gives the triangular quiver of this type. To reorder the edge multiplicities as \((a,b,ab-c)\), apply \hyperref[stmt:2.4]{Lemma 2.4} (reversal and cyclic permutation). We have \(\dim U=ab-c>0\). \par\noindent\textbf{(d) Equivalence of existence over a field.} Regularity of the completed version is preserved by \cite[Thm. 6.2]{KY}. The resulting reduced potential \(W'\) is homogeneous cubic, so \hyperref[stmt:2.2]{Lemma 2.2} allows us to return to the uncompleted version. Conversely, applying the construction above to a regular example of type \((a,b,ab-c)\) gives a regular example of type \((a,b,ab-(ab-c))=(a,b,c)\). This proves equivalence of existence.

\noindent\textbf{(e) Preservation of a single integral example.} For an integral example, denote the arrow spaces by \(X_{\mathbb Z},Y_{\mathbb Z},Z_{\mathbb Z}\) and regard the contraction \(m_{\mathbb Z}:Z_{\mathbb Z}^\vee\to Y_{\mathbb Z}\otimes_{\mathbb Z}X_{\mathbb Z}\) as an integer matrix. Since it is injective over every field, all nonzero invariant factors in its Smith normal form are 1. Thus its image \(R_{\mathbb Z}=\operatorname{im}m_{\mathbb Z}\) is a direct summand over the integers, and the quotient \(U_{\mathbb Z}\) is a free abelian group. For \(R_{\mathbb Z}\) take the basis \(m_{\mathbb Z}(z_l^\vee)\), and lift a basis of \(U_{\mathbb Z}\) to obtain an integral basis. In this basis, the splitting of the trivial part and the formula using the quotient map give \(W'_{\mathbb Z}\) with integer coefficients. Moreover, the split exact sequence
\[0\to R_{\mathbb Z}\to Y_{\mathbb Z}\otimes_{\mathbb Z}X_{\mathbb Z}\to U_{\mathbb Z}\to0\]
remains split exact after extension of scalars to any field \(k\). Thus \(U_{\mathbb Z}\otimes_{\mathbb Z}k\simeq (Y_k\otimes_k X_k)/\operatorname{im}m_{W_k}\), and the quotient map and the fixed basis are compatible with the same premutation and reduction construction. Hence extension of the single \(W'_{\mathbb Z}\) to each field realizes mutation, and it is regular over every field. Here the integer basis is fixed, and the theorem of Keller--Yang \cite[Thm. 6.2]{KY} is applied separately over each field. Also for integral examples, starting with a single integral example of the new type regular over every field and applying the same integral construction gives one of the original type, by involutivity of numerical mutation.\hfill\ensuremath{\square}

\subsection*{3.3. Numerical descent}\label{ux6570ux5024ux964dux4e0b}

\phantomsection\label{stmt:3.3}\textbf{Lemma 3.3.} For positive integers \(a,b,c\), if \(C=a^2+b^2+c^2-abc\leq0\), then a finite sequence of permutations and mutations preserving positive integers takes the type to one satisfying \(3\leq a\leq b\leq c\) and \(2c\leq ab\). If \(C=-2\), the terminal type is \((3,3,4)\).

\emph{Proof.} For the numerical descent below, see also \cite[Thm. 1.2]{BBH}. If the smallest entry is 1, then \(C=1+(b-c)^2+bc>0\); if it is 2, then \(C=4+(b-c)^2>0\). Order the entries in nondecreasing order. If \(2c>ab\), then \(c'=ab-c=(a^2+b^2-C)/c>0\) and \(c'<c\). Mutation preserves \(C\), so the descent by decreasing sum terminates after finitely many steps. The stopping condition is \(2c\leq ab\). At this point,

\[C\leq a^2-(a-2)b^2\leq a^2(3-a)\]

holds. If \(C=-2\), then \(a\geq4\) is impossible, and \(a=3,b\geq4\) is also impossible, since it implies \(C\leq-7\). If \(a=b=3\), only \(c=3,4\) are possible, and \(C=-2\) corresponds to \(c=4\).\hfill\ensuremath{\square}

We call a type in nondecreasing order satisfying this stopping condition a reduced type. This numerical condition is distinct from reducedness of a potential. Uniqueness of the terminal type is not needed for \hyperref[stmt:1.1]{Theorem 1.1}.

\section*{4. Universal nonexistence for type (3,3,4)}\label{ux578bux306eux666eux904dux975eux5b58ux5728}
\addcontentsline{toc}{section}{4. Universal nonexistence for type (3,3,4)}

\phantomsection\label{stmt:4.1}\textbf{Theorem 4.1.} For any homogeneous cubic potential \(W\) of type \((3,3,4)\) over any field \(k\), we have

\[\begin{gathered}\dim_k(A_W)_{5,02}\geq30,\\\dim_kH^{-1}(\Gamma_W)_{5,02}\geq1\end{gathered}\]

Consequently, no regular potential exists for type (3,3,4).

We prove the theorem in Sections 4.1--4.7. Whereas regularity requires dimension 29 (\hyperref[stmt:2.5]{Proposition 2.5}), a general linear section of the Segre variety supplies six points from which we construct thirty independent elements of the dual of the quotient. Upper semicontinuity extends the bound to all potentials; the Euler characteristic and the leftmost differential then give the negative cohomology bound. Finite-field computations are auxiliary checks, not hypotheses of the proof.

\subsection*{4.1. Notation and objective}\label{ux8a18ux53f7ux3068ux76eeux6a19}

Set \(X=Y=k^3,\quad Z=k^4\). We use ordinary coordinate tensors of \(k\)-vector spaces, with factors arranged in path traversal order. In particular, the space of paths of weight 5 from vertex 0 to vertex 2 is identified via
\[X\otimes Y\otimes Z\otimes X\otimes Y\longrightarrow e_2(kQ)_5e_0,\qquad x\otimes y\otimes z\otimes x'\otimes y'\longmapsto y'x'zyx\]
We use \(X\otimes Y\otimes Z\otimes X\otimes Y\) in this coordinate convention. By the isomorphism of Section 2.1, regard \(W\in Z\otimes Y\otimes X\), and denote the Jacobian algebra by \(A_W\). Write \(T(W)\in X\otimes Y\otimes Z\) for the coefficient tensor; duals and annihilators are those of ordinary vector spaces. We prove \(\dim_k(A_W)_{5,02}\geq30\) for every $W$. Since extension of fields preserves the cohomology in each fixed weight and the ranks of matrices, we may assume that \(k\) is algebraically closed (hence infinite) within the proof of Theorem 4.1 (Sections 4.1--4.7). The resulting dimension inequalities also hold over the original field.

In this section put \(\mathcal V=X^\vee\otimes Y^\vee\) and \(\mathcal V^\vee=X\otimes Y\). Using bases \((x_i),(y_j)\) and their dual bases, identify \(x_i\otimes y_j\) and \(x_i^\vee\otimes y_j^\vee\) with the matrix unit \(E_{ij}\) in their respective spaces. Under these identifications the natural dual pairing is
\[
\langle p,b\rangle=\sum_{i,j}p_{ij}b_{ij}
=\operatorname{tr}(p^{\mathsf T}b)
\qquad(p\in\mathcal V,\ b\in\mathcal V^\vee).
\]
In particular, writing \(\xi\in X^\vee,\eta\in Y^\vee\) as column vectors, \(\xi\otimes\eta\) corresponds to \(\xi\eta^{\mathsf T}\).

Let \(B\subset X\otimes Y\) be the image of the contraction map
\[
 Z^\vee\longrightarrow X\otimes Y,\qquad
 \zeta\longmapsto(\operatorname{id}_X\otimes\operatorname{id}_Y\otimes\zeta)(T(W)),
\]
and put \(P=B^\perp=\{p\in\mathcal V:\langle p,b\rangle=0\ \forall b\in B\}\). The space \(B\) is the quadratic relation space spanned by \(\partial_{z_l}W\), expressed in traversal order. Hence \(P\) consists of functionals annihilating these relations and is naturally identified with \(((X\otimes Y)/B)^\vee\). We first consider a general subspace with injective contraction, so that \(\dim B=4,\dim P=5\).

\subsection*{4.2. Six points on the Segre variety}\label{ux516dux3064ux306eux968eux65701ux884cux5217}

Let \(\Sigma=\mathbb P(X^\vee)\times\mathbb P(Y^\vee)\subset\mathbb P(\mathcal V)\simeq\mathbb P^8\) be the Segre embedding (projectivization parametrizes lines). Its points are the projective classes of nonzero rank-one tensors; it is smooth, integral and four-dimensional. Its hyperplane bundle is \(\mathcal H=\mathcal O_\Sigma(1,1)\). By the Künneth formula, \(h^0(\Sigma,\mathcal H^{\otimes t})=\binom{t+2}{2}^2\) for \(t\geq0\). The leading coefficient of the Hilbert polynomial is \(1/4\), so \(\deg\Sigma=4!/4=6\).

Cut successively by four general hyperplanes \(H_1,\ldots,H_4\). Bertini smoothness for a projective embedding holds in every characteristic (\cite[Tag 0FD6]{SP}). When the variety before cutting has dimension at least two, a general section is connected and smooth, hence integral (connectedness of hyperplane sections and Bertini, \cite[Tags 0FD9, 0G4G]{SP}). Thus
\[
 E=\Sigma\cap H_1\cap H_2\cap H_3\subset\mathbb P^5
\]
is a smooth integral curve, and the final section is a reduced scheme of length six, consisting of six distinct points \(q_1,\ldots,q_6\). Here \(\mathbb P^5=H_1\cap H_2\cap H_3\) and \(\mathbb P(P)=\bigcap_{r=1}^4H_r\). Genericity is justified in Section 4.4.

Since \(\omega_\Sigma\simeq\mathcal O_\Sigma(-3,-3)=\mathcal H^{-3}\), adjunction gives \(\omega_E\simeq(\omega_\Sigma\otimes\mathcal H^{\otimes3})|_E\simeq\mathcal O_E\). Hence the genus is one. The bundle \(\mathcal L_E=\mathcal O_E(1)\) has degree six, so Serre duality and Riemann--Roch give \(h^0(E,\mathcal L_E)=6\).

The Segre variety \(\Sigma\subset\mathbb P^8\) is nondegenerate. Over an algebraically closed field of arbitrary characteristic, a general hyperplane section of a reduced, connected, nondegenerate projective scheme is nondegenerate in that hyperplane (\cite[Lemma 1.4(i)]{BCG}). Applying this successively, we conclude that \(E\subset\mathbb P^5\) is nondegenerate. The restriction map
\[
 H^0(\mathbb P^5,\mathcal O(1))\longrightarrow H^0(E,\mathcal L_E)
\]
is therefore injective, and is an isomorphism since both dimensions are six.

Let \(\Delta=\sum_{i=1}^6q_i\) be the divisor cut out by the final hyperplane. We have \(\mathcal L_E\simeq\mathcal O_E(\Delta)\), and for each \(i\),
\[
 h^0(E,\mathcal L_E(-\Delta+q_i))
 =h^0(E,\mathcal O_E(q_i))=1
\]
by Riemann--Roch and \(\omega_E\simeq\mathcal O_E\). Thus the only hyperplane of \(\mathbb P^5\) containing any five points is the restriction of the final hyperplane, so the five points span \(\mathbb P(P)\). Taking representatives \(p_i=\xi_i\otimes\eta_i\in P\), any five are independent. All coefficients of the unique relation are nonzero; rescaling the representatives yields \(\sum_{i=1}^6p_i=0\).

\subsection*{4.3. Excluding rank one and consequences of a finite section}\label{ux975eux6d88ux6ec5ux6761ux4ef6ux3068ux4e8cux3064ux306eux88dcux984c}

\phantomsection\label{stmt:4.2}\textbf{Lemma 4.2.} A general \(B\in\operatorname{Gr}(4,X\otimes Y)\) contains no nonzero rank-one tensor.

\emph{Proof.} The Segre variety on the dual side, \(\Sigma'=\mathbb P(X)\times\mathbb P(Y)\subset\mathbb P(X\otimes Y)\), has dimension four. For the incidence variety
\[
 I=\{(q,B)\in\Sigma'\times\operatorname{Gr}(4,9):q\in\mathbb P(B)\},
\]
each fiber of the first projection is isomorphic to \(\operatorname{Gr}(3,8)\), by quotienting by the line corresponding to \(q\). Hence \(\dim I=4+15=19<20=\dim\operatorname{Gr}(4,9)\). The second projection is projective, so its image is a proper closed subset, and the claim holds on its complement.\hfill\ensuremath{\square}

\phantomsection\label{stmt:4.3}\textbf{Lemma 4.3.} For distinct points of the finite section in Section 4.2, the pairs \(\xi_i,\xi_j\) and \(\eta_i,\eta_j\) are each independent, and \(\xi_j\otimes\eta_i\notin P\).

\emph{Proof.} For example, if \([\xi_i]=[\xi_j]\), the line joining the points lies both in the Segre variety and in \(\mathbb P(P)\), contradicting finiteness. The second factor is analogous. If \(\xi_j\otimes\eta_i\in P\), the line joining this projective point to \([p_j]\) has a fixed first factor and again lies in the finite section, a contradiction.\hfill\ensuremath{\square}

\subsection*{4.4. Simultaneous genericity}\label{ux884cux5217ux65cfux306eux4e00ux822cux6027}

\phantomsection\label{stmt:4.4}\textbf{Lemma 4.4.} The properties in Sections 4.2--4.3 hold simultaneously on one nonempty Zariski-open subset of the space of potentials.

\emph{Proof.} Consider the open set of four independent hyperplane equations. For each \(1\leq r\leq4\), the condition that the differentials on \(\Sigma\) of the first \(r\) equations are dependent at a common zero is closed. Projecting the corresponding incidence set along the projective variety \(\Sigma\) gives a closed set. The open subset avoiding all four closed sets is nonempty by successive Bertini. On it the sections are smooth of expected dimension; for the first three, connectedness of ample hyperplane sections (\cite[Tag 0FD9]{SP}) also gives integrality. Nondegeneracy of each of the first three sections in its respective intersection of hyperplanes is also an open condition. Indeed, over this open set the families of sections are smooth and hence flat, and their ambient projective spaces form projective bundles, so the relative ideal sheaves are flat. The vanishing of the zeroth cohomology of their twists by degree one is open by upper semicontinuity. By successive application of \cite[Lemma 1.4(i)]{BCG} and Bertini, imposing all these open conditions still leaves a nonempty open set.

The morphism from independent ordered equations to their common kernel \(P\) is the locally trivial frame bundle over the Grassmannian (ordered bases of \(P^\perp\)); it is surjective and open. Thus there is a nonempty open set of \(P\)'s satisfying Section 4.2. Annihilator duality \(B\mapsto B^\perp\) is an isomorphism between \(\operatorname{Gr}(4,9)\) and \(\operatorname{Gr}(5,9)\). By irreducibility of the Grassmannian, this open set and the nonempty open set of Lemma 4.2 hold simultaneously. Lemma 4.3 follows from finiteness.

Finally, tensors for which \(Z^\vee\to X\otimes Y\) is injective form a nonempty open subset, and taking the image gives a surjective morphism to \(\operatorname{Gr}(4,9)\). The inverse image of the preceding open subset is therefore nonempty and open, hence dense in the irreducible affine space of potentials.\hfill\ensuremath{\square}

\subsection*{4.5. Thirty dual elements}\label{ux500bux306eux53ccux5bfeux5143}

Take \(W\) satisfying the genericity conditions of Section 4.4. Set \(D=(X\otimes Y)/B\), so that \(D^\vee=P\).

\noindent\textbf{(a) Description of the quotient.} Let the contraction images of the coefficient tensor \(T(W)\) by \(X^\vee,Y^\vee,Z^\vee\), respectively, be
\[R_X\subset Y\otimes Z,\qquad R_Y\subset Z\otimes X,\qquad R_Z=B\subset X\otimes Y\]
These are the relation spaces spanned by the cyclic derivatives, expressed in the coordinate convention of Section 4.1. First quotienting \(X\otimes Y\otimes Z\otimes X\otimes Y\) by the relations at the two occurrences of \(R_Z\) gives \(D\otimes Z\otimes D\). Let \(L\subset D\otimes Z\) be the image of \(X\otimes R_X\) and \(R'\subset Z\otimes D\) the image of \(R_Y\otimes Y\). The remaining relation space is \(L\otimes D+D\otimes R'\). Hence the component in question is
\[(A_W)_{5,02}\simeq (D\otimes Z\otimes D)/(L\otimes D+D\otimes R').\]

The dual of this quotient is a subspace of \(P\otimes Z^\vee\otimes P\). We therefore place the rank-one matrices \(p_i,p_j\) of Section 4.2 at the two ends and seek a middle functional annihilating the remaining quadratic relations. There are \(6\cdot5=30\) ordered pairs \((i,j)\) with distinct indices; constructing an independent element for each will give the desired lower bound.

\noindent\textbf{(b) Existence of the middle functional.} We show that for each \(i\ne j\) one can choose \(0\ne\zeta_{ij}\in(U_i+V_j)^\perp\), where \(U_i,V_j\) are defined below. Define the bilinear map \(\tau:X^\vee\times Y^\vee\to Z\) by \(\tau(\xi,\eta)=(\xi\otimes\eta\otimes\operatorname{id}_Z)(T(W))\). For every \(\zeta\in Z^\vee\),
\[
 \zeta(\tau(\xi,\eta))
 =\langle\xi\otimes\eta,
 (\operatorname{id}_X\otimes\operatorname{id}_Y\otimes\zeta)(T(W))\rangle.
\]
Thus \(\tau(\xi,\eta)=0\) if and only if \(\xi\otimes\eta\in P\). In particular, \(\tau(\xi_i,\eta_i)=0\), and for \(i\ne j\) the inequality \(\tau(\xi_j,\eta_i)\ne0\) follows from \hyperref[stmt:4.3]{Lemma 4.3}.

Put \(U_i=\tau(X^\vee,\eta_i),\quad V_j=\tau(\xi_j,Y^\vee)\). The respective defining maps have \(\xi_i\) and \(\eta_j\) in their kernels, so each image has dimension at most two. When \(i\ne j\) they have the common nonzero element \(\tau(\xi_j,\eta_i)\). Thus \(\dim(U_i+V_j)\leq3\). Since $Z$ has dimension four, we can choose \(0\ne\zeta_{ij}\in(U_i+V_j)^\perp\).

\noindent\textbf{(c) Functionals on the quotient.} We show that \(F_{ij}=p_i\otimes\zeta_{ij}\otimes p_j\) annihilates \(L\otimes D+D\otimes R'\). For instance, its value on a tensor in traversal coordinates is
\[
 F_{ij}(x\otimes y\otimes z\otimes x'\otimes y')
 =\xi_i(x)\eta_i(y)\zeta_{ij}(z)\xi_j(x')\eta_j(y')
\]
(evaluated via the quotient projection). An element of \(R_X\) is a contraction of \(T(W)\) by some \(\xi\in X^\vee\); its evaluation by \(\eta_i\otimes\zeta_{ij}\) is \(\zeta_{ij}(\tau(\xi,\eta_i))=0\). Likewise, evaluating an element of \(R_Y\) by \(\zeta_{ij}\otimes\xi_j\) gives \(\zeta_{ij}(\tau(\xi_j,\eta))=0\) for \(\eta\in Y^\vee\). Thus \(F_{ij}\) annihilates \(L\otimes D+D\otimes R'\) and defines a functional on the quotient.

\noindent\textbf{(d) Independence for reversed pairs.} The elements \(\zeta_{ij}\) and \(\zeta_{ji}\) are not proportional. Suppose that they are proportional, and let \(\zeta\in Z^\vee\) be a nonzero vector spanning their common line. Regard the contraction \(B_\zeta=(\operatorname{id}_X\otimes\operatorname{id}_Y\otimes\zeta)(T(W))\in B\subset X\otimes_kY\) as a linear map \(Y^\vee\to X\). Its kernel contains the linearly independent vectors \(\eta_i,\eta_j\), so its rank is at most one. Since \(Z^\vee\to B\) is injective, \(B_\zeta\ne0\). Hence \(B_\zeta\) is a nonzero rank-one element of \(B\), contradicting \hyperref[stmt:4.2]{Lemma 4.2}.

\noindent\textbf{(e) Independence of the thirty dual elements.} We show that all thirty \(F_{ij}\) are linearly independent. Suppose \(\sum_{i\ne j}\lambda_{ij}F_{ij}=0\). The elements \(p_{1}\), $\ldots$, \(p_{5}\) form a basis, and \(p_6=-\sum_{i\leq5}p_i\). For \(1\leq r\leq5\), comparing the components of type \(p_r\otimes(-)\otimes p_r\) gives \(-\lambda_{r6}\zeta_{r6}-\lambda_{6r}\zeta_{6r}=0\), so both coefficients vanish because \(\zeta_{r6}\) and \(\zeta_{6r}\) are not proportional. In the remaining twenty terms, the pairs of basis elements at the ends are distinct and \(\zeta_{ij}\) is nonzero, so all coefficients vanish. Thus we obtain thirty independent elements in the dual of the quotient, and \(\dim_k(A_W)_{5,02}\geq30\).

\subsection*{4.6. Extension to all potentials}\label{ux5168ux30ddux30c6ux30f3ux30b7ux30e3ux30ebux3078ux306eux62e1ux5f35}

In the basis of 324 paths in Section 4.1, form the matrix \(R(W)\) of size \(450\times324\) whose rows are the 450 insertions of quadratic relations. The four positions give \(144+81+81+144\) rows, and \(3\cdot3\cdot4\cdot3\cdot3=324\) columns. Its entries are linear forms in the 36 coefficients of \(W\), and
\[
 \dim_k(A_W)_{5,02}=324-\operatorname{rank}R(W).
\]
Thus dimension at least 30 is a Zariski-closed condition, given by vanishing of all minors of size 295. Section 4.5 proves it on the dense open subset of Lemma 4.4. Hence the closed subset is the entire space of potentials. This is the extension by upper semicontinuity of cokernel dimension, including tensors of lower contraction rank. No individual minor need be computed.

\subsection*{4.7. Negative cohomology}\label{ux8ca0ux30b3ux30dbux30e2ux30edux30b8ux30fc}

The Ginzburg complex of weight 5 from vertex 0 to vertex 2 has dimensions 8, 163, 450, and 324 in degrees $-3,-2,-1,0$, respectively (by counting ordinary arrows, reverse arrows, and vertex loops of weights 1, 2, and 3). A basis in degree $-3$ is \(z_j^*t_0, t_2z_j^*\) (\(j=0,1,2,3\)). The words \(z_j^*x_1^*x_1,\quad y_1y_1^*z_j^*\) appearing in the differential occur with coefficient $\pm1$ only for their respective basis elements, so the leftmost map is injective. The Euler characteristic is \(-8+163-450+324=29\). Write \(h^j=\dim_k H^j(\Gamma_W)_{5,02}\). From \(h^0\geq30\) and \(h^{-3}=0\) we obtain \(h^{-1}=h^0+h^{-2}-29\geq1\). Hence over a field of any characteristic, no \(W\) is Ginzburg regular.\hfill\ensuremath{\square}

\phantomsection\label{stmt:4.5}\textbf{Corollary 4.5.} Over any field \(k\), if a homogeneous cubic potential \(W\) on \(Q(a,b,c)\) is Ginzburg regular, then \(C=a^2+b^2+c^2-abc\ne-2\).

\emph{Proof.} Suppose \(C=-2\). By \hyperref[stmt:3.3]{Lemma 3.3}, a finite sequence of permutations and mutations preserving positive integers takes \((a,b,c)\) to \((3,3,4)\). By \hyperref[stmt:3.2]{Proposition 3.2} and \hyperref[stmt:2.4]{Lemma 2.4}, a Ginzburg-regular potential on \(Q(a,b,c)\) over \(k\) would yield one of type \((3,3,4)\) over \(k\), contradicting \hyperref[stmt:4.1]{Theorem 4.1}.\hfill\ensuremath{\square}

\subsection*{4.8. Insufficiency of Bocklandt's numerical necessary conditions}\label{sec:bocklandt_334}

For type 334, put
\[
 M=\begin{pmatrix}0&3&0\\0&0&3\\4&0&0\end{pmatrix},\quad
 D(t)=I-Mt+M^{\mathsf T}t^2-It^3,\quad F(t)=D(t)^{-1}.
\]
Here \(F(t)\) is a formal matrix series, not assumed to be the Hilbert matrix of an actual Jacobian algebra. For cubic potentials, the conditions (I1) and (I2) of \cite[\S~4.3]{B} and (I3) as printed in \cite{B} require coefficientwise nonnegativity of the three series
\[
 P_1=F,\qquad P_2=(M^{\mathsf T}-tI)F,\qquad
 P_3=(M-M^{\mathsf T}t-t^2I)F.
\]
respectively. Reversing the indexing convention for the adjacency matrix gives equivalent conditions for this type. Indeed, let \(J\) be the permutation matrix interchanging vertices 0 and 2. Then \(M^{\mathsf T}=JMJ^{-1}\), and regarding the three matrix series above as functions of \(M\), we have
\[
 P_\ell(M^{\mathsf T})=JP_\ell(M)J^{-1}\qquad(\ell=1,2,3).
\]
Thus in every degree the coefficients are related by a permutation of entries.

Remark (the sign in (I3) of \cite{B}). In both arXiv v1 and the published version, (I3) of \cite[\S~4.3]{B} is printed as \((M-M^{\mathsf T}t^{d-2}-t^{d-1})H\geq0\); the sign of the last term should be plus. Indeed, for the Hilbert matrix \(H=(I-Mt+M^{\mathsf T}t^{d-1}-It^{d})^{-1}\) of \cite[Thm.~4.6]{B} one has \(t(M-M^{\mathsf T}t^{d-2}+t^{d-1})H=H-I\), the Hilbert matrix of the image \(A_{\geq1}\) of the first differential \(d_1\) in the projective resolutions of the vertex simple modules. The printed form is not a necessary condition: for \(\mathbb C[x,y,z]\) (one vertex, three loops, \(W=xyz-xzy\), \(d=3\)) one has \([t^8](3-3t-t^2)(1-t)^{-3}=-1\).

Put \(A=\mathbb C[x,y,z]\). We verify that \(A\) is 3-Calabi--Yau in the sense of \cite{B}. In that paper, \(A\) is called 3-Calabi--Yau if \(D^b(\operatorname{fdmod} A)\) is 3-Calabi--Yau, where \(\operatorname{fdmod} A\) denotes the category of finite-dimensional left \(A\)-modules, written \(\operatorname{Rep} A\) in \cite[\S~2]{B}.

Put \(A^e=A\otimes_{\mathbb C}A^{\mathrm{op}}\). By the diagonal Koszul resolution, \(A\) is perfect over \(A^e\) (homologically smooth), and in the derived category of bimodules one has
\[
 \operatorname{RHom}_{A^e}(A,A^e)\simeq A[-3]
\]
(viewing right \(A^e\)-modules as \(A\)-bimodules by the usual interchange of factors). Thus \(A\) is a bimodule 3-CY algebra in the standard sense (see also \cite[Example 1.3.3]{Gin}). Consequently the full subcategory \(D_{\mathrm{fd}}(A)\) of the derived category of \(A\)-modules consisting of complexes with finite-dimensional total cohomology is 3-Calabi--Yau (\cite[Lemma 3.4]{Ke}). Since \(A\) is commutative, we do not distinguish left and right modules here.

It therefore suffices to show that the natural functor
\[
 D^b(\operatorname{fdmod} A)\longrightarrow D_{\mathrm{fd}}(A)
\]
is an equivalence. Write \(\operatorname{mod} A\) and \(\operatorname{Mod} A\) for the categories of finitely generated and all \(A\)-modules, respectively. First, \(\operatorname{fdmod} A\) is a Serre subcategory of \(\operatorname{mod} A\). Given a finite-dimensional submodule \(N\subseteq M\in\operatorname{mod} A\), put \(I=\operatorname{Ann}_A(N)\). The Artin--Rees lemma gives \(I^nM\cap N=0\) for sufficiently large \(n\), as in \cite[\S~1.15, Example (b)]{KeC}. Since \(A/I\) embeds into \(\operatorname{End}_{\mathbb C}(N)\), it is finite-dimensional. As \(A\) is Noetherian, each \(I^j/I^{j+1}\) (\(0\leq j<n\)) is a finitely generated \(A/I\)-module, so \(A/I^n\) is finite-dimensional, and hence so is \(M/I^nM\) since \(M\) is finitely generated. Thus \(N\) embeds into the finite-dimensional quotient \(M/I^nM\); by \cite[\S~1.15, Lemma (c1)]{KeC}, \(D^b(\operatorname{fdmod} A)\) is equivalent to the full subcategory of \(D^b(\operatorname{mod} A)\) consisting of complexes with finite-dimensional cohomology. Furthermore, since \(A\) is Noetherian, \(\operatorname{mod} A\) is a Serre subcategory of \(\operatorname{Mod} A\), and a surjection onto a finitely generated module restricts to a surjection from a finitely generated submodule. Hence, by \cite[Tag 0FCL]{SP}, \(D^-(\operatorname{mod} A)\) is equivalent to the full subcategory of \(D^-(\operatorname{Mod} A)\) consisting of complexes with finitely generated cohomology; restricting to objects with bounded cohomology gives the same statement for \(D^b(\operatorname{mod} A)\). Since objects of \(D_{\mathrm{fd}}(A)\) have bounded, finite-dimensional cohomology, restricting the two equivalences induced by the inclusions to objects with finite-dimensional cohomology and composing them gives the desired equivalence. Consequently \(A\) is 3-Calabi--Yau also in the sense of \cite{B}.

Among triangular quivers, type 333 (\(C=0\)) violates the printed form as well. The corrected condition \(P_3'=(M-M^{\mathsf T}t+t^2I)F\geq0\) follows from (I1), since \(tP_3'=F-I\). Moreover \(P_3'=P_3+2t^2F\), so the nonnegativity of \(P_3\) shown below is a stronger statement.

We show that type 334 satisfies these conditions.

Set \(s=t^3\). The common denominator is \(\det D(t)=(1-s)(1-4s+s^2)=1-5s+5s^2-s^3\). Since \(F=\operatorname{adj}(D)/\det D\), the numerators of the three matrix series have degree at most 8 in \(t\). Fix \(i,j\in\{0,1,2\}\), \(\ell\in\{1,2,3\}\), and \(r\in\{0,1,2\}\), and put \(f_n=[t^{3n+r}](P_\ell)_{ij}\) (\(n\geq0\)). Multiplying by the denominator and comparing coefficients gives
\[
 f_n=5f_{n-1}-5f_{n-2}+f_{n-3}\qquad(n\geq3).
\]
Since \(M\) counts arrows in one cyclic direction, each entry can have nonzero coefficients only in one residue class, namely \(r\equiv j-i-\varepsilon_\ell\pmod3\), where \((\varepsilon_1,\varepsilon_2,\varepsilon_3)=(0,2,1)\). The coefficients in the other residue classes are all zero. Writing \(F_m=[t^m]F(t)\), with \(F_0=I\) and \(F_m=0\) for \(m<0\), we obtain \(F_m=MF_{m-1}-M^{\mathsf T}F_{m-2}+F_{m-3}\) (\(m\geq1\)) from \(DF=I\). Computing with this recurrence for \(m\leq8\) and using the definitions of \(P_1,P_2,P_3\) above gives the following initial triples \((f_0,f_1,f_2)\) in the corresponding residue class of each entry.
\[
\begin{array}{c|ccc}
(i,j)&P_1&P_2&P_3\\ \hline
(0,0)&(1,12,56)&(15,88,364)&(10,32,109)\\
(0,1)&(3,24,105)&(33,168,675)&(3,18,57)\\
(0,2)&(5,29,120)&(4,43,195)&(5,19,62)\\
(1,0)&(9,48,195)&(3,27,120)&(9,30,99)\\
(1,1)&(1,19,91)&(8,53,224)&(17,53,179)\\
(1,2)&(3,24,105)&(12,63,255)&(3,18,57)\\
(2,0)&(4,25,105)&(23,119,480)&(4,17,55)\\
(2,1)&(9,48,195)&(3,48,225)&(9,30,99)\\
(2,2)&(1,12,56)&(8,60,259)&(10,32,109)\\
\end{array}
\]
In every initial triple, \(f_0>0\) and \(f_2-f_1>f_1-f_0>0\). The differences \(u_n=f_n-f_{n-1}\) (\(n\geq1\)) satisfy \(u_n=4u_{n-1}-u_{n-2}\) (\(n\geq3\)). If \(u_{n-1}>u_{n-2}>0\), then \(u_n>u_{n-1}>0\), so induction shows that all \(f_n\) are positive. Thus all three conditions hold in every degree.

On the other hand, Theorem 4.1 gives \(\dim_k(A_W)_{5,02}\geq30\) over any field, whereas \([t^5]F_{02}=29\). Thus this type admits no regular potential over any field. In particular, even over the complex numbers there is no cubic potential yielding a 3-Calabi--Yau Jacobian algebra in the sense of \cite[Thm. 4.6]{B}: that theorem would force its Hilbert matrix to equal \(F\), contradicting the dimension inequality above. Hence (I1)--(I3) are not sufficient, whether (I3) is read as printed or with the corrected sign.

\section*{5. Common regularity criteria}\label{ux6b63ux5247ux6027ux306eux5171ux901aux5224ux5b9a}
\addcontentsline{toc}{section}{5. Common regularity criteria}

\subsection*{5.1. The finite-dimensional algebra associated with a potential}\label{ux6709ux9650ux7a4dux8868ux3068ux5411ux304dux306eux898fux7d04}

In Sections 5.1--5.4, let \(k\) be an arbitrary field. Set \(S=\bigoplus_i ke_i\), \(V=X\oplus Y\oplus Z\), and \(W=\sum_{i,j,l}T_{ijl}z_l y_j x_i\). Bimodule duality \((-)^\vee\) exchanges endpoints, and dualizing a tensor product reverses the order of the factors. Let \(E=E_W\) be the algebra with components \(S,V^\vee,V,\bigoplus_i k\tau_i\) in degrees 0, 1, 2, and 3, respectively. Products of degree-one elements are given by
\[\begin{gathered}
x_i^\vee y_j^\vee=\sum_l T_{ijl}z_l,\qquad y_j^\vee z_l^\vee=\sum_i T_{ijl}x_i,\\
z_l^\vee x_i^\vee=\sum_j T_{ijl}y_j.
\end{gathered}\]
For an ordinary arrow \(u:i\to j\) and \(f\in V^\vee\), the corresponding products are \(fu=f(u)\tau_i\) and \(uf=f(u)\tau_j\). Noncomposable products and all other products of positive-degree elements are zero; the vertex actions are determined by endpoints.

We verify associativity. For a product of three positive-degree factors, only the case of total degree three requires checking: both parenthesizations of three degree-one elements give the same tensor coefficient. For total degree at least four both sides vanish. Setting \(\operatorname{tr}(\tau_i)=1\) and the trace of all other basis elements equal to zero, we obtain \(\operatorname{tr}(ab)=\operatorname{tr}(ba)\), and the pairings between degrees zero and three and between degrees one and two are nondegenerate. Hence this is a symmetric Frobenius algebra in the usual sense, of dimension \(6+2(a+b+c)\). Neither this terminology nor general Frobenius algebra theory is needed for the subsequent criteria.

\textbf{Opposite algebra.} The finite multiplication table used for the finite subspace criterion below is that of \(F=E^{\mathrm{op}}\) (the ordinary opposite algebra, without graded signs). The left-right symmetry of Tor,
\[\operatorname{Tor}^E_p(S,S)_q\simeq\operatorname{Tor}^F_p(S,S)_q,\]
obtained by exchanging tensor factors and using projective resolutions over the opposite algebra (see also \cite[Prop. 2.2.1]{BGS}), shows that \(E\) is Koszul if and only if \(F\) is Koszul. The difference between the cyclic order used in the certificates and the increasing-order notation for types is handled by \hyperref[stmt:2.4]{Lemma 2.4}.

\subsection*{5.2. Comparison via the bar complex}\label{bar-ux8907ux4f53ux306bux3088ux308bux6bd4ux8f03}

Let \(S_j=Ee_j/E_{>0}e_j\) be the simple left module at vertex \(j\). We say that \(E\) is Koszul if \(\operatorname{Tor}^E_p(S,S)_q=0\ (p\ne q)\), or equivalently if $S$ has a linear minimal graded projective resolution. A minimal resolution is constructed from homogeneous generators of each successive kernel modulo \(E_{>0}\). Tensoring with \(S\) makes the minimal differential zero, proving the equivalence. Applying \(\operatorname{Hom}_E(-,S)\) gives the same diagonal vanishing condition (with the endpoints exchanged and the internal degree counted as the positive degree of a generator).

\phantomsection\label{stmt:5.1}\textbf{Proposition 5.1.} For \(W\) over any field \(k\) and the associated algebras \(E=E_W, F=E^{\mathrm{op}}\) defined above, for each weight \(q\geq0\) and each \(0\leq p\leq q\) there is a linear isomorphism, componentwise at the vertices,

\[H^{p-q}(\Gamma_W)_q\simeq\operatorname{Ext}^{p,q}_E(S,S)\]

Ext is taken in the category of left modules, with the correspondence of vertex components given by
\[e_jH^{p-q}(\Gamma_W)_qe_i\simeq\operatorname{Ext}^{p,q}_E(S_j,S_i)\]
Consequently, \(W\) is Ginzburg regular if and only if \(E\) is Koszul, or equivalently, \(F\) is Koszul.

\emph{Proof.}\par\noindent\textbf{(a) Linear isomorphism in fixed weight.} Put \(J=E_{>0}\). The relative normalized bar resolution of the simple left module \(S_j\) is \(B_p=E\otimes_S J^{\otimes_S p}\otimes_S S_j\). Each term is projective since \(S\) is semisimple, and exactness follows by normalization of the usual bar resolution. For the differential \(B_p\to B_{p-1}\) take the internal product sign to be \((-1)^{p-1-k}\) (factors \(k,k+1\), indexed from 1), and the sign of the leftmost action to be \((-1)^{p-1}\). This differs from the usual bar differential only by an overall sign. Upon applying \(\operatorname{Hom}_E(-,S_i)\), the leftmost action term vanishes.

The Hom adjunction gives
\[\operatorname{Hom}_E(B_p,S_i)\simeq(e_iJ^{\otimes_S p}e_j)^\vee,\]
where \(\operatorname{Hom}\) here includes all internal degrees. Taking all vertex components together, write \(\mathcal B^{p,q}=((J^{\otimes_S p})_q)^\vee\) for the underlying spaces of the dual bar complex and \(\delta:\mathcal B^{p,q}\to\mathcal B^{p+1,q}\) for its differential. Reversing tensor factors under dualization and identifying the duals of \(E_1,E_2,E_3\) with ordinary arrows, reverse arrows, and vertex loops, respectively, gives the natural linear isomorphism
\[\Phi_{0,p,q}:\mathcal B^{p,q}\xrightarrow{\sim}(\Gamma_W)_q^{p-q}.\]
Indeed, a word of length \(p\) and total weight \(q\) has cohomological degree \(p-q\). Compatibility with the differentials is not yet asserted.

\noindent\textbf{(b) Chain isomorphism by sign adjustment.} The term splitting the factor at position \(h\) of a dual word of length \(p\) into weights \(r,s\) corresponds to multiplying factors \(k,k+1\) in the original word of length \(p+1\) before dualization. Reversing factors gives \(h=p+1-k\), so the original sign is \((-1)^{p-k}=(-1)^{h-1}\). Read the dual word, that is, the product expression \(g_1\cdots g_p\) in \(\Gamma_W\), from left to right and put \(n_l=\mathrm{wt}(g_l)\). Define the linear automorphism \(\Sigma\) on each ordered weight component by
\[\begin{gathered}
\Sigma(g_1\cdots g_p)=\sigma(n_1,\ldots,n_p)g_1\cdots g_p,\\
\sigma(n_1,\ldots,n_p)=(-1)^{\sum_{l=1}^{p-1}(n_1+\cdots+n_l-1)}\qquad(p\ge1),
\end{gathered}\]
and take the identity in length zero. Put \(\Phi=\Sigma\circ\Phi_0\), where \(\Phi_0\) is the direct sum of the above isomorphisms; we show that \(d\circ\Phi=\Phi\circ\delta\). Splitting the weight \(n_h=r+s\) into \(r,s\) inserts a single new prefix term \(\sum_{l<h}n_l+r-1\) in the exponent, leaving all other prefix terms unchanged. Thus the resulting sign is
\[(-1)^{\sum_{l<h}(1-n_l)+r-1}.\]
This is the product of the Leibniz sign for dual generators of cohomological degree \(1-n\) and the generator splitting sign \((-1)^{r-1}\). A generator of weight one cannot split. Splitting in weight two is dual to the product of two degree-one elements and agrees with cyclic differentiation. Splitting in weight three is dual to the evaluation products. Reversal under dualization sends the products \(uf\) and \(fu\) of Section 5.1 to \(uu^*\) (\(r=1\)) and \(u^*u\) (\(r=2\)), respectively, with positive and negative generator splitting signs. Thus at vertex \(i\) gives \(\sum_{t(u)=i}uu^*-\sum_{s(u)=i}u^*u\). Hence \(\Phi\) is an isomorphism of complexes. \par\noindent\textbf{(c) Equivalence of regularity and Koszulity.} In each vertex component we obtain \(e_jH^{p-q}(\Gamma_W)_qe_i\simeq\operatorname{Ext}^{p,q}_E(S_j,S_i)\). Since every bar factor has positive internal degree, the components with \(p>q\) vanish. Thus vanishing in negative degree \(p-q<0\) is equivalent to the vanishing of all off-diagonal Ext components, hence to Koszulity. Passage to the opposite algebra exchanges left and right modules, so \(\operatorname{Tor}^E_p(S,S)_q\) and \(\operatorname{Tor}^F_p(S,S)_q\) are linearly isomorphic and their diagonal vanishing conditions agree. Characteristic two is handled by reducing the integral signs. No comparison of Yoneda products is needed for this argument.\hfill\ensuremath{\square}

\hyperref[stmt:5.1]{Proposition 5.1} is an explicit form of the bigraded Koszul duality for cubic potentials in \cite[\S~2.4, Prop. 2.3]{Li}. The original result states a quasi-isomorphism of bigraded \(A_\infty\) algebras over a semisimple ground ring. Here we prove directly only the necessary linear isomorphisms in fixed weight over arbitrary fields, tracking the endpoints of simple left modules and the signs. We do not use Prop. 2.4 of that paper, which additionally assumes finite dimensionality in each ordinary cohomological degree; neither Yoneda products nor a quasi-isomorphism with the double dual are needed for our criterion.

\subsection*{5.3. Finite subspace certificates}\label{ux6709ux9650ux90e8ux5206ux7a7aux9593ux306eux8a3cux660eux66f8}

Let the degree-one arrow space of the opposite algebra \(F\) be \(V_i=e_{i+1}F_1e_i\) (indices modulo \(3\)). This is the linear dual of the original arrow space \(e_{i+1}Ve_i\). Via the natural dual pairing, view the coefficient tensor as a trilinear form \(T:V_0\times V_1\times V_2\to k\), using the same notation for its cyclic permutations. Write \(P_i=Fe_i\) for the left projective modules. For \(u\in V_i,\ v\in V_{i+1}\), the product is \(vu=T(u,v,-)\in V_{i+2}^\vee\), and products between degrees one and two are given by evaluation. For a subspace \(U\subset V_i\) define
\[I_i(U)=FU,\qquad B_i(U)=\operatorname{span}\{T(u,v,-):u\in U,v\in V_{i+1}\}\]
For \(J\subset V_i\) and \(a\in V_i\), define the colon submodule for right multiplication \(f\mapsto fa\) by
\[(I_i(J):a)=\{f\in P_{i+1}:fa\in I_i(J)\}\]
This is a left submodule of \(P_{i+1}\) and is the kernel of the composite \(P_{i+1}\to P_i/I_i(J)\) given by right multiplication. We refer to the degree-one and degree-two components of this colon submodule as the degree-one and degree-two colons, respectively.

Assume the full-space product image condition \(B_i(V_i)=V_{i+2}^\vee\). Then $F$ is generated in degree one (evaluation products generate degree three as well). The left submodule \(I_i(U)\subseteq P_i\) has component $U$ in degree one, \(B_i(U)\) in degree two, and $k$ if $U\ne0$ and zero if $U=0$ in degree three; its degree-zero component is zero.

\phantomsection\label{stmt:5.2}\textbf{Proposition 5.2 (Finite subspace criterion).} Over a field \(k\), consider \(F,V_i,B_i\) as above. Assume that \(B_i(V_i)=V_{i+2}^\vee\) for all \(i\). For each \(i\) let \(\mathcal F_i\) be a family of subspaces of \(V_i\) such that \(0,V_i\in\mathcal F_i\). Suppose that for each nonzero \(U\in\mathcal F_i\) there exist \(J\in\mathcal F_i\), \(a\in U\setminus J\), and \(C\in\mathcal F_{i+1}\) satisfying the following three conditions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(U=J\oplus ka\).
\item
  \(C\ne0\), \(T(a,C,-)\subset B_i(J)\), and \(\dim C=\dim V_{i+1}-\dim B_i(U)+\dim B_i(J)\).
\item
  If \(J=0\), then \(B_{i+1}(C)=a^\perp\); if \(J\ne0\), then \(B_{i+1}(C)=V_i^\vee\).
\end{enumerate}

Then \(W\) is Ginzburg regular. Here \(a^\perp=\{f\in V_i^\vee:f(a)=0\}\).

\emph{Proof.}\par\noindent\textbf{(a) Colon equality.} For \(U,J,a,C\) satisfying conditions 1--3, we prove
\[(I_i(J):a)=I_{i+1}(C).\]
Both sides are graded submodules, so compare them degree by degree.
\begin{itemize}
\item Degree zero: the colon is zero since \(a\notin J\).
\item Degree one: it is the kernel of \(V_{i+1}\to V_{i+2}^\vee/B_i(J),\ v\mapsto T(a,v,-)+B_i(J)\). By condition 1 its image is \(B_i(U)/B_i(J)\). The inclusion and dimension equality in condition 2 identify the kernel with \(C\).
\item Degree two: by evaluation the colon is \(a^\perp\) if \(J=0\) and \(V_i^\vee\) if \(J\ne0\). By condition 3 it agrees in either case with \(B_{i+1}(C)\).
\item Degree three: the colon is the entire component since products of degree four are zero. By \(C\ne0\) in condition 2 the degree-three component of \(I_{i+1}(C)\) is also the entire component.
\end{itemize}
All other degrees are zero, giving the required equality.

\noindent\textbf{(b) Short exact sequence.} Using (a), we obtain the following graded short exact sequence:
\[0\to(P_{i+1}/I_{i+1}(C))(-1)\xrightarrow{\,\cdot a\,}P_i/I_i(J)\to P_i/I_i(U)\to0.\]
The first map is induced by right multiplication \(f\mapsto fa\) and is injective by (a). Its image is \(I_i(U)/I_i(J)\) by condition 1, and the shift \((-1)\) compensates for the increase in internal degree under right multiplication. The second map is the natural quotient map.

\noindent\textbf{(c) Diagonal vanishing of Tor.} For all vertices \(i\) and \(U\in\mathcal F_i\), we prove
\[\operatorname{Tor}^F_p(S,P_i/I_i(U))_q=0\qquad(p\ne q)\]
simultaneously by induction in the lexicographic order on \((p,\dim_k U)\). For \(p=0\) this holds because the module is generated in degree zero, and for \(U=0\) because it is projective. In the remaining cases use the exact segment of the long exact sequence from (b),
\[
\begin{aligned}
\operatorname{Tor}^F_p(S,P_i/I_i(J))_q
 &\longrightarrow\operatorname{Tor}^F_p(S,P_i/I_i(U))_q\\
 &\longrightarrow\operatorname{Tor}^F_{p-1}(S,P_{i+1}/I_{i+1}(C))_{q-1}.
\end{aligned}
\]
The left term vanishes by induction since \(\dim J=\dim U-1\), and the right term since \(p-1<p\) and \(q-1\ne p-1\). Hence the middle term vanishes.

\noindent\textbf{(d) Simple modules and regularity.} By the full-space product image condition, for \(U=V_i\) the quotient \(P_i/I_i(V_i)=Fe_i/F_{>0}e_i\) is the simple left module at vertex \(i\). Their direct sum is \(S\), so (c) gives Koszulity of \(F\). By \hyperref[stmt:5.1]{Proposition 5.1}, \(W\) is Ginzburg regular.\hfill\ensuremath{\square}

This is a semisimple-degree-zero version of the Koszul filtration criterion. Koszul filtrations were introduced for commutative graded algebras by Conca--Trung--Valla \cite[Def. 1.1, Prop. 1.2]{CTV} and developed by Piontkovski \cite[Def. 4, Prop. 2.1]{P} for right ideals of noncommutative standard algebras generated in degree one with degree-zero part a field. Here we prove the result directly for \(S=\bigoplus_i ke_i\), using quotients of the individual left projective modules, the above exact sequence, and double induction on Tor. Finiteness of the families is not needed for the mathematical criterion, but we take finite families in the certificates. Acyclicity of the colon references is not necessary, since $p$ decreases.

We apply this criterion to coordinate subspaces in Section 7 and to general subspaces specified by integer coordinates (the signed subspace certificate) in Section 8.1. The cyclic order specified in the finite certificates is \((X,Y,Z)\) for type (3,4,5) and \((X,Z,Y)\) for the starting examples of bridge extensions. These are the arrow labels and cyclic orders fixed in the certificates, not a change in the manuscript convention for \(X,Y,Z\). In the latter case we regard the quiver as having its edges reordered by \hyperref[stmt:2.4]{Lemma 2.4} when necessary.

\subsection*{5.4. The standard potential complex}\label{ux6a19ux6e96ux30ddux30c6ux30f3ux30b7ux30e3ux30ebux8907ux4f53}

The following criterion for the one-sided standard complex is related to the Calabi--Yau criterion via the bimodule standard potential complex over the complex numbers \cite[Thm. 4.3]{B}, to the matrix Hilbert series formula \cite[Thm. 4.6]{B}, and to the superpotential criteria over the complex numbers for Koszulity together with the CY property, and for \(N\)-Koszulity together with the twisted CY property (\cite[Thms. 6.2, 6.8]{BSW}, respectively). Also, \cite[Lem. 8.6]{RRg} characterizes the twisted 3-CY property for algebras of twisted semipotentials by a matrix Hilbert series identity and vanishing of the graded left and right socles. Rather than applying these results directly, we identify the standard complex with the ordinary Koszul complex and use classical Koszul duality to establish sufficiency for Ginzburg regularity.

Let \(W\) be a concise homogeneous cubic potential. Write \(A=A_W=T_S(V)/(R)\), where $R$ is the quadratic relation space spanned by the independent cyclic derivatives. Set \(C_i=E_i^\vee\), with \(C_0=S,\ C_1=V,\ C_2=R\) (identified by cyclic differentiation) and \(C_3=\bigoplus_i ke_i\). The space \(C_{3}\) embeds into \((V\otimes_S R)\cap(R\otimes_S V)\) by the cyclic tensors written starting at each vertex. Explicitly the map is \(e_i\mapsto\sum_{s(u)=i}\partial_uW\otimes u\). At each vertex \(i\), the right factors \(u\) are distinct basis arrows, and conciseness gives \(\partial_uW\ne0\). Since at least one arrow leaves each vertex, the image at each vertex is nonzero; the images belong to distinct vertex components, so the map is injective.

Consider the complex of right \(A\)-modules (retaining the left vertex components)
\[0\to C_3\otimes_S A\xrightarrow{d_3} R\otimes_S A\xrightarrow{d_2} V\otimes_S A\xrightarrow{d_1} A\to S\to0\]
Place \(C_j\) in internal degree \(j\). The differentials are \(d_1(u\otimes a)=ua\), \(d_2(r\otimes a)=\sum u\otimes va\) (where \(r=\sum u\otimes v\)), and \(d_3(e_i\otimes a)=\sum_{s(u)=i}\partial_uW\otimes ua\). The identity \(d^2=0\) follows from the intersection above. We establish three facts for testing exactness of the standard complex.\par\noindent\textbf{(a) Exactness at the two right-hand terms.} We verify exactness at \(A\) and \(V\otimes_S A\). Set \(T=T_S(V)\), \(I=TRT\), and \(T_+=\bigoplus_{n\ge1}V^{\otimes_S n}\). The isomorphism \(V\otimes_S T\simeq T_+\) separating the leftmost factor, together with exactness of tensoring over \(S\), gives \(V\otimes_S A\simeq T_+/(VI)\). In this description \(d_1\) is the restriction of the quotient map; its image is \(A_{>0}\) and its kernel is \(I/(VI)\). On the other hand, the image of \(d_2\) is \((RT+VI)/(VI)\). Indeed, lifting \(r\otimes a\) to \(r\otimes\widetilde a\), the map \(d_2\) corresponds to the residue class of \(r\widetilde a\). We have \(I=TRT=RT+VI\): if the path on the left has length zero the term lies in \(RT\); if it has positive length, separating the leftmost arrow shows that the term lies in \(VI\). The reverse inclusion is clear. Thus \(\ker d_1=\operatorname{im}d_2\), and also \(\operatorname{im}d_1=\ker(A\to S)\).

\noindent\textbf{(b) Identification of the leftmost kernel.} The leftmost kernel corresponds to \(K=\{a\in A:Va=0\}\). Explicitly, write an element of \(C_3\otimes_S A\) uniquely as \(\sum_i e_i\otimes e_i a\). Its image under \(d_3\) is \(\sum_u\partial_uW\otimes ua\). Since the cyclic derivatives are independent by conciseness, this image vanishes if and only if \(ua=0\) for every arrow \(u\). Therefore \(\ker d_3\simeq K(-3)\), preserving both vertex components. \par\noindent\textbf{(c) Exactness from the Euler identity.} We show that \(HD=I\) and \(K=0\) imply exactness. Let \(M\) be the adjacency matrix, set \(D(t)=I-Mt+M^{\mathsf T}t^2-It^3\), and let \(H\) be the Hilbert matrix of \(A\). With the indexing convention of Section 2.2, the Euler identity of the above complex is \(HD-I=H_2-H_3\), with \(H_3=t^3H_K\). Here \(H_j\) denotes the Hilbert matrix of the homology at position \(j\) of the standard complex. Thus if \(HD=I\) and \(K=0\), the complex is exact.

\phantomsection\label{stmt:5.3}\textbf{Proposition 5.3 (Standard complex criterion).} For a concise \(W\) over a field \(k\), if the above standard complex is exact, then \(W\) is Ginzburg regular. In particular, \(H(t)D(t)=I\) and \(K=0\) are sufficient conditions.

\emph{Proof.} We use the ordinary Koszul complex of a quadratic algebra, without comparing universal twisted complexes.\par\noindent\textbf{(a) Terms of the Koszul complex.} In general, for a quadratic algebra \(A=T_S(V)/(R)\), set \(L_0=S\), \(L_1=V\), and for \(n\geq2\) set

\[L_n=\bigcap_{j=0}^{n-2} V^{\otimes_S j}\otimes_S R\otimes_S V^{\otimes_S(n-2-j)}.\]

For the quadratic dual \(A^!=T_S(V^\vee)/(R^\perp)\) we have \((A^!_n)^\vee=L_n\). This follows because the degree-$n$ part of the relation ideal is a sum of subspaces, whose annihilator is the intersection of their respective annihilators (with order reversed under duality). The differential of the right Koszul complex \(L_n\otimes_S A\) moves the rightmost factor of \(L_n\) into the product with \(A\).

\noindent\textbf{(b) \(C_3=L_3\) and \(L_n=0\) for \(n\ge4\).} Assume the standard complex is exact. In internal degree three, \(d_2\) is \(R\otimes_S V\hookrightarrow V^{\otimes_S3}\twoheadrightarrow V\otimes_S(V^{\otimes_S2}/R)\), whose kernel is \((V\otimes_S R)\cap(R\otimes_S V)=L_3\). In the same internal degree, \(d_3\) is \(C_3\hookrightarrow R\otimes_S V\), so exactness identifies \(C_3=L_3\). Next, in internal degree four, \(d_3\) is
\[L_3\otimes_S V\hookrightarrow R\otimes_S V^{\otimes_S2}\twoheadrightarrow R\otimes_S(V^{\otimes_S2}/R)\]
Its kernel is therefore \((L_3\otimes_S V)\cap(R\otimes_S R)\). Since \(L_3\otimes_S V\subset R\otimes_S V^{\otimes_S2}\) and exactness of tensor products gives \((R\otimes_S V^{\otimes_S2})\cap(V^{\otimes_S2}\otimes_S R)=R\otimes_S R\), the kernel coincides with \((L_3\otimes_S V)\cap(V^{\otimes_S2}\otimes_S R)=L_4\). Injectivity of the leftmost map gives \(L_4=0\). For \(n\ge4\) we have \(L_{n+1}\subset L_n\otimes_S V\), so all higher spaces vanish. Hence the standard complex coincides with the ordinary right Koszul complex.

\noindent\textbf{(c) Identification of the quadratic dual.} The algebra $E$ is generated in degree one: conciseness makes the degree-two product surjective, and evaluation generates degree three. With the convention reversing the factors in tensor duality, for example \(x_i^\vee y_j^\vee\) is the dual basis element corresponding to \(y_j x_i\). The quadratic product corresponds to restriction to the relation space \(R\), so its kernel is \(R^\perp\). Thus \(A^!\to E\) is surjective. The dimensions in each degree are the dimensions of \(L_{n}\), so the identifications of \(L_{0}\), $\ldots$, \(L_{3}\) above and \(L_{\geq4}=0\) show that this is an isomorphism.

\noindent\textbf{(d) Koszul duality and regularity.} The standard complex coincides with the ordinary right Koszul complex, and its exactness gives a linear graded projective resolution of \(S\). Hence \(A\) is Koszul. This also follows by applying \cite[Thm. 2.6.1]{BGS} to the opposite algebra and using preservation of Koszulity under passage to the opposite algebra (\cite[Prop. 2.2.1]{BGS}). In general, the quadratic dual of a left finite Koszul algebra (each graded component is a finitely generated left module over its degree-zero ring) is Koszul (\cite[Prop. 2.9.1]{BGS}). Here \(A_0=S=\bigoplus_i ke_i\) is semisimple, and \(V\) is finite-dimensional, so each \(A_n\) is finite-dimensional and in particular finitely generated as a left \(A_0\)-module. The theorem therefore applies, and \(E\simeq A^!\) is Koszul. By \hyperref[stmt:5.1]{Proposition 5.1}, \(W\) is regular.\hfill\ensuremath{\square}

\subsection*{5.5. Extension to arbitrary commutative rings}\label{ux4efbux610fux306eux53efux63dbux74b0ux3078ux306eux62e1ux5f35}

The following proposition is a standard fact about bounded complexes of finite free abelian groups. We include the proof for use in extension of scalars to arbitrary commutative rings.

\phantomsection\label{stmt:5.4}\textbf{Proposition 5.4.} Let \(K^\bullet\) be a bounded complex of finite free \(\mathbb Z\)-modules in nonpositive degrees. If for every field \(k\) we have \(H^j(K^\bullet\otimes_{\mathbb Z} k)=0\) (\(j<0\)), then the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(K^\bullet\) is isomorphic to a direct sum of a finite free \(\mathbb Z\)-module concentrated in degree zero and finitely many contractible two-term complexes (two-term complexes with an isomorphism as differential).
\item
  For every commutative ring \(R\), we have \(H^j(K^\bullet\otimes_{\mathbb Z}R)=0\) (\(j<0\)), and the natural map
  \[H^0(K^\bullet)\otimes_{\mathbb Z}R\longrightarrow H^0(K^\bullet\otimes_{\mathbb Z}R)\]
  is an isomorphism of finite free \(R\)-modules.
\end{enumerate}

\emph{Proof.} If there are no nonzero terms in negative degrees, the conclusion is immediate. Otherwise take the lowest nonzero term \(K^j\ (j<0)\). Over every field, \(d^j\) is injective (there is no incoming term). All nonzero Smith invariant factors are one: the column rank over $\mathbb Q$ is maximal, and the rank does not drop modulo any prime $p$, so no factor is divisible by $p$. Hence over the integers we obtain a decomposition \(K^{j+1}=\operatorname{im}d^j\oplus L\), and \(d^j\) is an isomorphism \(K^j\to\operatorname{im}d^j\). Since \(d^{j+1}d^j=0\), this two-term complex splits off as a direct summand. The remaining complex still has zero negative cohomology over every field. Repeating this procedure from the lowest degree splits off all negative terms in contractible two-term complexes. The remaining module in degree zero is finite free, proving (1). The isomorphisms and direct sum decompositions persist after extension of scalars to any commutative ring \(R\), and the contractible two-term complexes remain contractible. Hence negative cohomology vanishes and zeroth cohomology is isomorphic to the scalar extension of the remaining finite free module in degree zero. Moreover, since \(K^\bullet\) is concentrated in nonpositive degrees, \(H^0(K^\bullet)=\operatorname{coker}d^{-1}\). Right exactness of tensor products shows that the natural comparison map in degree zero is an isomorphism, proving (2).\hfill\ensuremath{\square}

Assume that extension of scalars of the integral potential \(W\) to each field is Ginzburg regular. Then \(\Gamma_{W,\mathbb Z}\) in each fixed weight is a finite free complex satisfying the hypotheses of Proposition 5.4, so negative cohomology vanishes after extension to any commutative ring, and zeroth cohomology is finite free in each weight. No argument using the universal coefficient exact sequence or \(\operatorname{Tor}_1^{\mathbb Z}\) is needed. The proposition also applies to the integral potentials obtained by mutation in \hyperref[stmt:3.2]{Proposition 3.2}.

\section*{6. General PBW constructions}\label{ux4e00ux822cpbwux69cbux6210}
\addcontentsline{toc}{section}{6. General PBW constructions}

\subsection*{6.1. Critical pairs and counting normal words}\label{ux81e8ux754cux5bfeux3068ux6b63ux5e38ux8a9eux8a08ux6570}

\cite[Lemma 5.1]{B} assumes, over the complex numbers, that each vertex is the source of at least two arrows and the target of at least two arrows. Here we specialize its method for resolving critical pairs to triangular quivers and cubic potentials, and give a direct proof that applies, under the hypotheses stated below, over arbitrary fields and to monic relations with integer coefficients.

Consider a homogeneous cubic potential \(W\) over a field \(k\). Fix an order on the arrows in each direction and extend these orders to a total order on all arrows. The arrow sequence of the path \(p=u_m\cdots u_1\) in traversal order is \((u_1,\ldots,u_m)\). Compare paths first by length and, for equal lengths, lexicographically from the right end of the product notation. This order is compatible with multiplication of paths on both sides. We call the largest monomial in the support (basis paths with nonzero coefficients) of a nonzero element its leading word, and call the first and last arrows in a traversal sequence its initial and terminal arrows, respectively. Suppose that each cyclic derivative of \(W\) is nonzero and monic (has leading coefficient 1), and that their leading words are pairwise distinct. Let \(\mathcal L\) be the set of these leading words, called forbidden words. A path containing no forbidden word as a contiguous subword is called a normal word. When two rules apply at overlapping positions (or one leading word is contained in the other), the two one-step reductions constitute a critical pair and their difference is the critical difference; the containment case is an inclusion ambiguity. In this paper, a PBW construction means a construction in which the quadratic relations form a Gröbner basis and the corresponding normal words form a basis of the quotient algebra. Suppose that for each vertex there is exactly one path \(zyx\) of length 3 starting at that vertex for which \(yx,zy\in\mathcal L\). Suppose further that no path of length 4 contains three consecutive overlapping forbidden words, and that in each direction there is an arrow that is not the terminal arrow of any forbidden word.

\phantomsection\label{stmt:6.1}\textbf{Lemma 6.1.} If the above hypotheses hold over a field \(k\), the cyclic derivatives form a Gröbner basis of the Jacobian ideal and \(W\) is Ginzburg regular. If an integer-coefficient potential \(W\) satisfies these hypotheses over the integers (in particular, if all its cyclic derivatives have leading coefficient 1), the same conclusion holds after extension of scalars to any field.

\emph{Proof.}\par\nopagebreak\noindent\textbf{(a) Gröbner basis and normal-word basis.} Write \(W_{i}\) for the cyclic representative of $W$ starting at a fixed vertex $i$ (rotate each cubic term exactly once into this representative).

\[ W_i=\sum_{s(u)=i}(\partial_u W)u=\sum_{t(v)=i}v\partial_v W. \]

Let \(\gamma\beta\alpha\) be the largest word of \(W_i\), where \((\alpha,\beta,\gamma)\) is its arrow sequence in traversal order. It is the leading word of \((\partial_\alpha W)\alpha\) and \(\gamma\partial_\gamma W\) on the respective sides. Thus \(\beta\alpha,\gamma\beta\) are forbidden words, and by hypothesis \(\gamma\beta\alpha\) is the unique overlap at that vertex. The critical difference for the monic quadratic rules is

\[ \gamma\partial_\gamma W-(\partial_\alpha W)\alpha=\sum_{u\ne\alpha,s(u)=i}(\partial_u W)u-\sum_{v\ne\gamma,t(v)=i}v\partial_v W. \]

Every multiple of a relation on the right has leading word strictly smaller than \(\gamma\beta\alpha\). Indeed, the above cyclic representatives group the support by initial or terminal arrow, so there is no cancellation between groups and none of the displayed multiples contains the largest word. Put \(p_i=\gamma\beta\alpha\) and let \(U_i\) be the span of length-three paths starting at vertex \(i\) that are strictly smaller than \(p_i\). Each quadratic rule preserves length and endpoints, and every word produced by a replacement is strictly smaller than the word replaced. Thus reductions within \(U_i\) remain in \(U_i\). Since \(p_i\) is the unique overlap at vertex \(i\), at most one rule applies to any basis word of \(U_i\).

Let \(N_i\subseteq U_i\) be the subspace spanned by the normal basis words of \(U_i\). Define the normal-form map \(\operatorname{NF}:U_i\to N_i\) by the following recursion on basis words, extended linearly. Leave a normal word unchanged; otherwise apply the unique rule and repeat on the resulting linear combination of strictly smaller words. The decrease in the term order ensures termination, and \(\operatorname{NF}\) is invariant under each reduction within \(U_i\). Each multiple of a relation on the right belongs to \(U_i\) and reduces to zero in one step by applying the corresponding monic rule to its leading word. Hence its normal form is zero, and linearity gives zero normal form for the critical difference. Both one-step reductions of \(p_i\) belong to \(U_i\), and their difference is the displayed critical difference up to sign. Their normal forms therefore coincide. This explicitly realizes the resolution condition of the Diamond lemma \cite[Thm. 1.2 (a\textquotesingle)]{D} by multiples of relations smaller than the ambiguous word. The same argument applies separately at each vertex; no induction resolving critical pairs across vertices is needed.

Since the quadratic leading words are distinct, there are no inclusion ambiguities. Replacements at disjoint positions commute. Since each rule preserves endpoints, the Diamond lemma (\cite[Thm. 1.2, \S~9.4]{D}) applies to rewriting in the linearized path category over the coefficient ring. Thus we obtain a normal-word basis in every length (also for monic rules over the integers). This argument does not require an a priori count of normal words.

\noindent\textbf{(b) Hilbert matrix identity.} Next let \((H_n)_{ij}\) be the number of normal words of length \(n\) from vertex \(i\) to vertex \(j\), with zero matrices for negative indices and \(H_0=I\). By the normal-word basis, \(H(t)=\sum_{n\geq0}H_nt^n\) is the matrix Hilbert series of \(A=A_W\). Write \(M\) for the adjacency matrix. For each arrow \(u:i\to j\), the leading word of its cyclic derivative is a path from \(j\) to \(i\), and these leading words are pairwise distinct. Hence the matrix counting forbidden words by endpoints is \(M^{\mathsf T}\). From \(H_{n-1}M\), which counts the normal words of length $n-1$ followed by one arrow, remove those whose last two arrows in traversal order form a forbidden word. There are \(H_{n-2}M^{\mathsf T}\) candidates (as a matrix indexed by endpoints) obtained by appending a forbidden word to a normal path of length $n-2$. However, candidates that already become nonnormal when the initial arrow of that forbidden word is appended must not be subtracted. These correspond exactly to words whose last three arrows in traversal order form an overlap of two forbidden words. There is one overlap starting at each vertex, and it ends at the same vertex. Appending such an overlap to any normal path of length $n-3$ still gives a normal word when only the initial arrow of the overlap is appended: otherwise three forbidden words would overlap consecutively in length 4. The correction is therefore \(H_{n-3}\). The cases $n=1,2$ also follow under the negative-index convention.

\[H_n=H_{n-1}M-H_{n-2}M^{\mathsf T}+H_{n-3}.\]

Consequently \(H(t)(I-Mt+M^{\mathsf T}t^2-It^3)=I\). \par\noindent\textbf{(c) Vanishing annihilator and regularity.} For each vertex \(i\), choose an arrow \(u:i\to j\) that is not the terminal arrow of any forbidden word. For a normal word \(p\) ending at \(i\), the extension \(up\) is normal. Distinct normal words have distinct extensions, so left multiplication \(e_iA\to e_jA,\ p\mapsto up\) is injective. Since \(A=\bigoplus_i e_iA\) and \(ua=u(e_i a)\), every component of an element annihilated by left multiplication by all arrows is zero. Hence \(K=\{a\in A:Va=0\}=0\). The cyclic derivatives in the three directions are independent because their leading words are distinct (conciseness). Regularity follows from \hyperref[stmt:5.3]{Proposition 5.3}.\hfill\ensuremath{\square}

\subsection*{6.2. Simultaneous extension}\label{ux540cux6642ux62e1ux5927}

Starting with a potential \(W\) on \(Q(a,b,c)\) satisfying the hypotheses of the preceding section, we construct a potential \(W^+\) on \(Q(a+1,b+1,c+1)\) satisfying the same hypotheses.

Add one new arrow in each direction, denoted by \(X,Y,Z\), respectively, to obtain \(Q(a+1,b+1,c+1)\) from \(Q(a,b,c)\). We call the arrows of the original quiver \(Q(a,b,c)\) old arrows and the added arrows new arrows.

Choose old arrows \(x,y,z\) in the respective directions that do not occur as terminal arrows of forbidden words. Extend the total order on the arrows, preserving the order among the old arrows and making every new arrow smaller than every old arrow, and set
\[W^+=W+ZYx+ZyX+zYX.\]

The new terms in the cyclic derivatives with respect to the old arrows have new initial arrows, so the leading words remain unchanged. For the new arrows \(X,Y,Z\) we have
\[\begin{gathered}
\partial_XW^+=Zy+zY,\qquad
\partial_YW^+=xZ+Xz,\qquad
\partial_ZW^+=Yx+yX.
\end{gathered}\]
Since the old arrows at the right ends are larger than the new arrows, the leading words are \(Zy,Xz,Yx\), respectively. Their terminal arrows are new arrows, and no forbidden word has a new initial arrow. Moreover, the initial arrows \(x,y,z\) of the new forbidden words are not terminal arrows of old forbidden words. Thus no new overlaps are introduced, and the old overlaps at each vertex are preserved. Three consecutive overlapping forbidden words in a path of length 4 would either contain a new forbidden word and hence a new overlap, or consist entirely of old forbidden words, contradicting the old hypothesis. Thus the condition excluding such paths is preserved. Since all terminal arrows of new forbidden words are new arrows, \(x,y,z\) still do not occur as terminal arrows of forbidden words. We call this operation simultaneous extension; it can be repeated arbitrarily many times.

\subsection*{6.3. Seeds with three arrows in one direction}\label{ux4e09ux77e2ux7a2e}

The three-arrow seed is the following starting potential on $Q(3,n,n)$. For any \(n\geq3\), set

\[\begin{aligned} U_n={}&z_ny_2x_1+\sum_{j=3}^n z_{j-1}y_jx_1+z_1y_3x_2+z_ny_1x_2\\ &+z_{n-1}y_1x_3+z_{n-2}y_2x_3+\sum_{j=4}^n z_{j-3}y_jx_3.\end{aligned}\]

In each direction, arrows with smaller indices are larger in the order. The leading words of the cyclic derivatives are listed below.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Derivative & Leading word \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(x_1,x_2,x_3\) & \(z_ny_2,z_ny_1,z_{n-1}y_1\) \\
\(y_1,y_2,y_3\) & \(x_3z_{n-1},x_3z_{n-2},x_2z_1\) \\
\(y_j\) (\(j\geq4\)) & \(x_3z_{j-3}\) \\
\(z_1,z_n\) & \(y_3x_2,y_2x_1\) \\
\(z_k\) (\(2\leq k\leq n-1\)) & \(y_{k+1}x_1\) \\
\end{longtable}

Each leading word is obtained by comparing the smallest indices in the cyclic derivative of the displayed potential. For instance, in the derivative with respect to \(y_j\) (\(j\geq4\)), we have \(z_{j-3}>z_{j-1}\). For \(n=3\), the corresponding sums are empty. All forbidden words are distinct, and the intersections of the sets of initial and terminal arrows are the singletons \(\{x_2\}\), \(\{y_2\}\), and \(\{z_{n-1}\}\). Each of these common arrows is the initial arrow of precisely one forbidden word and the terminal arrow of precisely one forbidden word. The three overlaps are \(z_ny_2x_1,x_3z_{n-1}y_1,y_3x_2z_1\). Their terminal arrows \(z_n,x_3,y_3\) are not initial arrows of any forbidden word. We can choose \(x_1,y_1,z_1\) in the respective directions as arrows that do not occur as terminal arrows of forbidden words. Apply \hyperref[stmt:6.1]{Lemma 6.1}. Performing simultaneous extension $a-3$ times with $n=b-a+3$ yields type $(a,b,b)$.

\subsection*{6.4. Rectangular seeds}\label{ux9577ux65b9ux5f62ux7a2e}

A rectangular seed is a starting potential based on a set of cells in a rectangle. Assume \(4\leq a\leq b\) and put \(p=a-2\geq2,\ q=b-2\geq2\). Choose a set $D$ of cells of a \(p\times q\) rectangle with \(|D|=c-2\) containing the entire first row, the first $p-1$ cells of the first column, and $(p,q)$. The union of the prescribed cells has $p+q-1$ elements, so this is possible if \(a+b-3\leq c\leq(a-2)(b-2)+2\). Take the arrows to be (\(H_{1}\), $\ldots$, \(H_{p}\), $m,t$), ($S,\eta$, \(L_{1}\), $\ldots$, \(L_{q}\)), and ($h,v$, \(z_{ij}\) for $(i,j)\in D$).

\[\begin{aligned} W_D={}&\sum_{(i,j)\in D} z_{ij}L_jH_i+v\eta H_1+hL_qm+\sum_{i=2}^p z_{i-1,1}SH_i\\ &+vSm+z_{p,q}St+h\eta t+\sum_{j=1}^{q-1}z_{1,j+1}L_jt.\end{aligned}\]

In the first two directions, the arrows decrease in the displayed order. In the third direction, take \(h>z_{p,q}>v\), with all three larger than every remaining arrow. Among the remaining arrows, those with larger column indices are larger; the order within each column is arbitrary.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Derivative & Leading word \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(H_1,H_i\) (\(i\geq2\)) & \(v\eta,z_{i-1,1}S\) \\
\(m,t\) & \(vS,z_{p,q}S\) \\
\(S,\eta\) & \(tz_{p,q},th\) \\
\(L_j\) (\(j<q\)), \(L_q\) & \(tz_{1,j+1},mh\) \\
\(h,v,z_{ij}\) & \(L_qm,\eta H_1,L_jH_i\) \\
\end{longtable}

In the cyclic derivative with respect to \(H_1\) we have \(\eta>L_j\), and for \(H_i\) (\(i\geq2\)) we have \(S>L_j\). In the derivatives with respect to \(m,t\), the arrow \(S\) is also larger than the other candidates. For \(S\), the arrow \(z_{p,q}\) is larger than \(v,z_{i-1,1}\), and for \(\eta\) we have \(h>v\). For \(L_j\) (\(j<q\)), the arrow in column \(j+1\) is larger than those in column \(j\). For \(L_q\), the largest arrow is \(h\). For \(h,v\), the leading words are determined by \(m>t\) and \(H_1>m\), respectively. The other candidates for \(z_{ij}\), when present, are \(SH_{i+1}\) ($j=1$, \(i<p\)), \(L_{j-1}t\) ($i=1$, \(j\geq2\)), and \(St\) ($(i,j)=(p,q)$); all are smaller than \(L_jH_i\). Thus the table holds for every such $D$.

The only common arrows in the initial and terminal arrow sets of $X,Y,Z$ are \(m,\eta,z_{p,q}\), respectively. Each is the initial arrow of precisely one forbidden word and the terminal arrow of precisely one forbidden word. The three overlaps are \(v\eta H_1,tz_{p,q}S,L_qmh\). Their terminal arrows \(v,t,L_q\) are not initial arrows of forbidden words. We may choose \(H_1,S,h\) in the respective directions as arrows not occurring as terminal arrows of forbidden words. Apply \hyperref[stmt:6.1]{Lemma 6.1}.

\subsection*{6.5. Coverage of the PBW range}\label{pbwux7bc4ux56f2ux306eux5168ux88abux8986}

\phantomsection\label{stmt:6.2}\textbf{Theorem 6.2.} If positive integers \(a,b,c\) satisfy \(3\leq a\leq b\leq c\leq(a-2)(b-2)+2\), there exists a single integer-coefficient homogeneous cubic potential on \(Q(a,b,c)\) that is Ginzburg regular after extension of scalars to every field.

\emph{Proof.} Suppose \(3\leq a\leq b\leq c\leq(a-2)(b-2)+2\). If \(c=b\), use the construction in Section 6.3. If \(c>b\), then \(a\geq4\). Put \(d=c-b\geq1,\ r=\max(0,a+b-c-3)\). If \(r=0\), apply Section 6.4. If \(r>0\), set
\[(a',b',c')=(d+3,b-a+d+3,b-a+2d+3).\]
Then \(a',b'\geq4\), \(c'=a'+b'-3\), and
\[(a'-2)(b'-2)+2-c'=d(b-a)+d^2\geq0.\] Apply Section 6.4 and perform simultaneous extension \(r\) times to obtain the desired type. Every coefficient is 1. Sections 6.1--6.4 apply in all characteristics, and \hyperref[stmt:5.4]{Proposition 5.4} is also applicable.\hfill\ensuremath{\square}

\section*{7. Bridge extension}\label{ux67b6ux6a4bux62e1ux5927}
\addcontentsline{toc}{section}{7. Bridge extension}

Unlike simultaneous extension in Section 6, the construction in this section fixes the number of arrows in one direction and permits the other two numbers to increase by different amounts. We express the Koszul filtration criterion of Section 5.3 in terms of sets of basis indices and use bridge extensions preserving this criterion to treat infinite families not covered by the PBW construction of Section 6.

\subsection*{7.1. Coordinate certificates}\label{ux5ea7ux6a19ux8a3cux660eux66f8}

Let $k$ be an arbitrary field and let $I_0,I_1,I_2$ be the basis index sets of the three arrow directions in traversal order. Take the dual bases with the same indices for the degree-one part of $F$ in Section 5.3, and read $i$ modulo $3$.

\begin{definitionA}{Partial Latin support}
A subset $\mathcal S\subseteq I_0\times I_1\times I_2$ of the product of finite sets is a partial Latin support if every two-factor projection $\mathcal S\to I_i\times I_j$ ($0\le i<j\le2$) is injective and every one-factor projection $\mathcal S\to I_i$ is surjective.
\end{definitionA}

Regard $I_0$ as row indices, $I_1$ as column indices and $I_2$ as cell values. A partial Latin support is then a partially filled table with at most one value in each cell, no repeated value within any row or column, and every index occurring.

Writing $a_{i,w_i}$ for the ordinary arrow with index $w_i$ in direction $i$, the potential is
\[W=\sum_{w\in\mathcal S}T_w a_{2,w_2}a_{1,w_1}a_{0,w_0},\]
where every $T_w$ is nonzero. All coefficients in the initial examples are one. Write $u_{i,x}$ ($x\in I_i$) for the basis of $V_i$ in Section 5.3 and $u_{i+2,z}^\vee$ ($z\in I_{i+2}$) for the dual basis of $V_{i+2}^\vee$. Then
\[
u_{i+1,y}u_{i,x}=
\begin{cases}
T_w u_{i+2,z}^\vee & (w\in\mathcal S,\ w_i=x,\ w_{i+1}=y,\ w_{i+2}=z),\\
0 & (\text{if no such }w\text{ exists}).
\end{cases}
\]
Injectivity of the projection to factors $(i,i+1)$ makes $w$ unique when it exists, and injectivity for $(i,i+2)$ makes the nonzero products for distinct $y$ with fixed $x$ nonzero multiples of distinct basis elements. Thus product images and degree-one colons can be described by sets of basis indices.

A coordinate subspace is a subspace spanned by a subset of a fixed basis. Identifying such subspaces with their basis index sets, denote the basis index set of the product image in Section 5.3 by
\[B_i:\mathcal P(I_i)\to\mathcal P(I_{i+2}),\qquad B_i(U)=\{w_{i+2}:w\in\mathcal S,\ w_i\in U\}.\]
Since every index occurs, $B_i(I_i)=I_{i+2}$.

\begin{definitionA}{Direct coordinate certificate}
For each $i$ let $\mathcal F_i\subseteq\mathcal P(I_i)$. Suppose that the family \(\mathcal F_{i}\) contains both the empty set and the full set \(I_{i}\). We express the one-dimensional extensions of subspaces in the Koszul filtration criterion of Section 5.3 (Proposition 5.2) by adding a single basis index. Call each member of $\mathcal F_i$ a state, and call the operation of adding one index $x\in I_i\setminus J$ to a state $J$ to obtain a state $U=J\sqcup\{x\}\in\mathcal F_i$ a step.

For each nonempty \(U\in \mathcal F_i\), choose one step \(J\in \mathcal F_i,\ x\notin J,\ U=J\cup\{x\}\) and require that

\(D=I_{i+1}\setminus\{w_{i+1}:w\in\mathcal S,\ w_i=x,\ w_{i+2}\notin B_i(J)\}\)

be nonempty and belong to \(\mathcal F_{i+1}\), and that \(B_{i+1}(D)\) be \(I_i\setminus\{x\}\) if \(J=\varnothing\) and \(I_i\) if \(J\ne\varnothing\).

For each nonempty state $U$, represent its chosen step together with the corresponding set $D$ of basis indices of the degree-one colon (see below) by the triple $(J,x,D)$, and call it the designated step of $U$. The three families together with these choices form a direct coordinate certificate. A designated step with $J=\varnothing$ is called a principal step. Following the predecessors of $U$ in the designated steps and reversing their order gives
\[\varnothing=U_0\subsetneq U_1\subsetneq\cdots\subsetneq U_m=U,\qquad |U_j|=j,\quad m=|U|.\]
We call this the flag of $U$.
\end{definitionA}

We check the correspondence with Proposition 5.2. Here $J,U,D,B_i(J),B_i(U)$ also denote their coordinate subspaces. The equality $U=J\oplus ku_{i,x}$ is condition 1. By the product formula above, the nonzero basis images under the map induced by right multiplication,
\[V_{i+1}\longrightarrow V_{i+2}^\vee/B_i(J),\qquad v\longmapsto vu_{i,x}+B_i(J),\]
are independent, and the kernel has basis index set exactly $D$. We also call this index set the degree-one colon. The image is $B_i(U)/B_i(J)$, so rank-nullity gives the dimension equality in condition 2 of Proposition 5.2, and the kernel property together with $D\ne\varnothing,\ D\in\mathcal F_{i+1}$ gives the rest of that condition. The degree-two colon is the annihilating hyperplane of $u_{i,x}$ in a principal step and the whole degree-two component otherwise; the equality for $B_{i+1}(D)$ is condition 3.

The degree-three colon is the entire degree-three component since $F_4=0$. On the other hand, $D\ne\varnothing$ ensures that the left submodule generated by $D$ contains this entire component. The degree-zero colon is zero since $x\notin J$, giving the colon equality in every degree. Following predecessors decreases the number of elements of the state, but references to other states via degree-one colons may be cyclic: the corresponding Tor degree decreases in the double induction of Proposition 5.2. Thus \hyperref[stmt:5.1]{Proposition 5.1} and Proposition 5.2 apply, and every potential with nonzero coefficients on a partial Latin support admitting a direct coordinate certificate is Ginzburg regular over any field.

\subsection*{7.2. Conditions for preservation of a bridge}\label{ux6a4bux306eux4fddux5b58ux6761ux4ef6}

\begin{definitionA}{Bridge and admissible set}
Fix a partial Latin support and a direct coordinate certificate for it.
For \(\alpha\in I_0,\ z_0\in I_1\) and nonempty \(L\subseteq I_0\setminus\{\alpha\}\), put \(H_L=I_0\setminus L,\quad S_L=\{\alpha\}\cup L\). We call $z_0$ a bridge and $L$ an admissible set for it if the following four conditions hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For every $y\in I_2$, $(\alpha,z_0,y)\notin\mathcal S$.
\item
  For each nonempty state $U\in\mathcal F_1$, let $(J,x,D)$ be its designated step (so $U=J\sqcup\{x\}$). If $x=z_0$, then $B_1(U)=B_1(J)$.
\item
  \(H_L\in \mathcal F_0\) and \(B_0(H_L)=I_2\).
\item
  For the designated step $(J,x,D)$ of each nonempty state $U\in\mathcal F_2$, its set $D$ of degree-one colon indices satisfies \(D\cap S_L\ne\varnothing\).
\end{enumerate}
\end{definitionA}

We call $z_0$ a bridge because it serves as an index connecting the old support to the newly added support.

The roles of the four conditions are as follows. Condition 1 prevents a collision of two-factor projections with the added support points. Condition 2 ensures that removing the old bridge from a state leaves its product image unchanged. Condition 3 ensures the required membership and product image of the degree-one colon $H_L$ at steps adding the new index $y^*$, and condition 4 ensures that the product images of the degree-one colons of the designated steps of nonempty states in the old family $\mathcal F_2$ also contain the new index $y^*$. These assertions are verified in the proof below.

\begin{definitionA}{Family of admissible sets}
For the same partial Latin support and direct coordinate certificate, and fixed $\alpha\in I_0,\ z_0\in I_1$, a nonempty family
\[\mathcal L\subseteq\mathcal P(I_0\setminus\{\alpha\})\setminus\{\varnothing\}\]
is called a family of admissible sets if every member $L$ satisfies the four conditions above. Such a family is used for repeated extensions and need not contain all possible admissible sets. Since $I_0$ is finite, so is $\mathcal L$.
\end{definitionA}

\begin{definitionA}{Bridge extension}
Choose an admissible set $L$ for the fixed $\alpha,z_0$. Take a new index $y^*$ and distinct new indices $z_\beta$ for $\beta\in L$, and put
\[I'_0=I_0,\qquad I'_1=I_1\sqcup\{z_\beta:\beta\in L\},\qquad I'_2=I_2\sqcup\{y^*\}.\]
We call the operation of replacing the support by
\[\mathcal S'=\mathcal S\cup\{(\alpha,z_0,y^*)\}\cup\{(\beta,z_\beta,y^*):\beta\in L\}\]
bridge extension. In the table interpretation, place the new value $y^*$ in the empty cell $(\alpha,z_0)$ of the old bridge column, and for each $\beta\in L$ place the same value in cell $(\beta,z_\beta)$ of a new column. The indices $z_\beta$ are distinct from old indices and are taken afresh at each iteration.

For the extended potential, retain the old coefficients and choose nonzero coefficients $\lambda_0,\lambda_\beta\in k$ for the new terms:
\[\begin{aligned}
W'={}&W+\lambda_0 a_{2,y^*}a_{1,z_0}a_{0,\alpha}\\
&+\sum_{\beta\in L}\lambda_\beta a_{2,y^*}a_{1,z_\beta}a_{0,\beta}.
\end{aligned}\]
In our integer-coefficient construction all new coefficients are also one.
\end{definitionA}

\phantomsection\label{stmt:7.1}\textbf{Proposition 7.1 (Preservation under bridge extension).} Suppose the following data are given.
\begin{itemize}
\item Finite sets $I_0,I_1,I_2$ and a partial Latin support $\mathcal S\subseteq I_0\times I_1\times I_2$.
\item A direct coordinate certificate for $\mathcal S$ as in Section 7.1.
\item Fixed elements $\alpha\in I_0,\ z_0\in I_1$.
\item A nonempty family $\mathcal L\subseteq\mathcal P(I_0\setminus\{\alpha\})\setminus\{\varnothing\}$.
\end{itemize}
Suppose that every $L\in\mathcal L$ satisfies the four bridge conditions with respect to the same $\alpha,z_0$ and the given direct coordinate certificate.

Choose any $L\in\mathcal L$, and let $\mathcal S'$ be the support obtained by bridge extension using $L$. Then:
\begin{enumerate}
\item $\mathcal S'$ is a partial Latin support in $I'_0\times I'_1\times I'_2$.
\item There exists a direct coordinate certificate for $\mathcal S'$.
\item The certificate in (2) can be chosen so that, for every $\beta\in L$ and every $L'\in\mathcal L$, the four bridge conditions hold for $\alpha,z_\beta,L'$.
\end{enumerate}
Thus any new $z_\beta$ may be chosen as the next bridge while keeping $\alpha$ and the family of admissible sets $\mathcal L$ fixed.

\emph{Proof.} Write \(I'_0=I_0,\ I'_1=I_1\sqcup N,\ I'_2=I_2\sqcup\{y^*\}\) for the extended sets, where \(N=\{z_\beta:\beta\in L\}\), and put \(E=\{z_0\}\cup N\). Denote the extended product images by \(B'_i\). Each old nonempty state is equipped with one designated step \((J,x,D)\). The new support retains injectivity of the two-factor projections and the occurrence of every index: the only pair containing no new index that could conflict with an old pair is \((\alpha,z_0)\), which is excluded by condition 1. The added triples have distinct projections onto each of the three pairs of factors. This proves conclusion (1). We prove conclusion (2) in (a)--(d) and conclusion (3) in (e).

\textbf{(a) Construction and properties of the base family without the bridge.} Since extension may change the product image of the old bridge \(z_0\), first form the base family
\[
\mathcal G=\{U\setminus\{z_0\}:U\in\mathcal F_1\}
\subseteq\mathcal P(I_1\setminus\{z_0\})
\]
by removing \(z_0\) from old states, and subsequently add back the needed indices. Only indices within states are removed; no support point or quiver arrow is deleted.

\textbf{Claim (a).} The following three properties hold.
\begin{enumerate}
\item[(a1)] For every \(U\in\mathcal F_1\),
\[
B'_1(U\setminus\{z_0\})=B_1(U\setminus\{z_0\})=B_1(U).
\]
\item[(a2)] For every \(U\in\mathcal F_1\),
\[
U\setminus\{z_0\}=\varnothing\iff U=\varnothing.
\]
\item[(a3)] For every nonempty state \(G\in\mathcal G\), there exist a nonempty state \(U\in\mathcal F_1\) and its designated step \((J,x,D)\) such that
\[
x\ne z_0,\qquad G=U\setminus\{z_0\}
=(J\setminus\{z_0\})\sqcup\{x\}.
\]
The predecessor \(J\setminus\{z_0\}\) belongs to \(\mathcal G\) and, by (a2), is empty exactly when the old predecessor \(J\) is empty.
\end{enumerate}

\emph{Proof of Claim (a).}
(a1): If \(z_0\in U\), let \(J_0\) be the predecessor in the flag of \(U\) at the step that adds \(z_0\). Bridge condition 2 gives
\[
B_1(J_0\cup\{z_0\})=B_1(J_0).
\]
Since \(J_0\subseteq U\setminus\{z_0\}\), we have
\[
B_1(\{z_0\})\subseteq B_1(J_0)
\subseteq B_1(U\setminus\{z_0\}).
\]
Thus \(B_1(U\setminus\{z_0\})=B_1(U)\). This equality also holds trivially if \(z_0\notin U\). Moreover, the \(I'_1\)-components of all added support points lie in \(E\), which is disjoint from \(U\setminus\{z_0\}\). Hence its product image is unchanged by bridge extension, giving the first equality in (a1).

(a2): Since every index occurs, \(B_1(\{z_0\})\ne\varnothing\). If \(\{z_0\}\in\mathcal F_1\), then (a1) gives \(B_1(\{z_0\})=B_1(\varnothing)=\varnothing\), a contradiction. Thus \(\{z_0\}\notin\mathcal F_1\) and deleting \(z_0\) from a nonempty state leaves it nonempty.

(a3): Write \(G=U\setminus\{z_0\}\) and let \((J,x,D)\) be the designated step of \(U\). If \(x\ne z_0\), this gives the required expression. If \(x=z_0\), then \(G=J\) is itself a nonempty old state not containing \(z_0\); take this \(G\) as \(U\) and use its designated step instead. This proves (a1)--(a3). We do not yet claim that \(\mathcal G\) gives a direct coordinate certificate.

\textbf{(b) Construction of the three new families.} Since $I'_0=I_0$, retain the states of family 0. In family 1, build the target states required as new degree-one colons from the base family one index at a time. In family 2, retain the old states and adjoin $y^*$ to those that need it. For the designated step \((J,x,D)\) of a nonempty state in the old family \(\mathcal F_0\), denote the degree-one colon computed in the extended support by \(D'_0(J,x)\). Using the set \(S_L\) defined above, it is given explicitly by

\[
\begin{aligned}
D'_0(J,x)={}&(D\setminus\{z_0\})\\
&\cup\{z_0:z_0\in D,\ (x\ne\alpha\ \text{or}\ J\cap S_L\ne\varnothing)\}\\
&\cup\{z_\beta:\beta\in L,\ (x\ne\beta\ \text{or}\ J\cap S_L\ne\varnothing)\}.
\end{aligned}
\]

Here a conditional singleton is understood to be empty if the condition fails. The formula follows from \(B'_0(J)=B_0(J)\cup\{y^*:J\cap S_L\ne\varnothing\}\) and the fact that the only added triples are \((\alpha,z_0,y^*)\) and \((\beta,z_\beta,y^*)\).

Let \(\mathcal T\subseteq\mathcal P(I'_1)\) be the family of required target states in the new family, consisting of all these \(D'_0(J,x)\) together with \(I'_1\). For each \(T\in\mathcal T\), put \(G_T=T\setminus E\) and list \(T\cap E\) in a fixed order as \(e_1,\dots,e_r\). Define \(P_j(T)=G_T\cup\{e_1,\dots,e_j\}\) (\(0\le j\le r\)). The $P_j(T)$ are intermediate states in the sequence of one-element additions from $G_T$ to $T$; include them as well to provide designated steps for the target states. Let \(\mathcal D\subseteq\mathcal P(I_2)\) be the family of old states to which $y^*$ must be added, consisting of the sets \(D\) of degree-one colon indices of all designated steps of nonempty states in the old family \(\mathcal F_1\) with added element \(x\ne z_0\), together with the full old set \(I_2\). Define the three new families by

\[\begin{gathered} \mathcal F'_0=\mathcal F_0,\\ \mathcal F'_1=\mathcal G\cup\{P_j(T):T\in\mathcal T,\ 1\le j\le |T\cap E|\},\\ \mathcal F'_2=\mathcal F_2\cup\{D\cup\{y^*\}:D\in\mathcal D\} \end{gathered}\]

\textbf{Claim (b).} The three families just defined satisfy the following properties.
\begin{enumerate}
\item[(b1)] For each \(i\), \(\varnothing,I'_i\in\mathcal F'_i\subseteq\mathcal P(I'_i)\).
\item[(b2)] For every \(T\in\mathcal T\), \(G_T\in\mathcal G\), \(G_T\ne\varnothing\), and
\[
P_0(T)=G_T,\quad P_{|T\cap E|}(T)=T,\quad
P_j(T)\in\mathcal F'_1\quad(0\le j\le |T\cap E|).
\]
In particular, \(\mathcal T\subseteq\mathcal F'_1\).
\item[(b3)] For every \(R\in\mathcal D\), \(R\in\mathcal F_2\), \(R\ne\varnothing\), and \(R\cup\{y^*\}\in\mathcal F'_2\).
\end{enumerate}

\emph{Proof of Claim (b).}
First verify (b2). For every \(T=D'_0(J,x)\), the explicit formula above gives \(G_T=D\setminus\{z_0\}\). The old degree-one colon \(D\) is a nonempty state of \(\mathcal F_1\), so the definition of \(\mathcal G\) and (a2) give \(G_T\in\mathcal G\) and \(G_T\ne\varnothing\). For \(T=I'_1\), the set \(G_T=I_1\setminus\{z_0\}\in\mathcal G\) is likewise nonempty. The remaining equalities and memberships follow from the definitions of \(P_j(T)\) and \(\mathcal F'_1\). This also covers \(T\cap E=\varnothing\), when \(T=P_0(T)=G_T\).

(b3): Each member of \(\mathcal D\) is an old degree-one colon or the full old index set \(I_2\), so is nonempty and belongs to \(\mathcal F_2\). The membership of \(R\cup\{y^*\}\) follows from the definition of \(\mathcal F'_2\).

(b1): Each member of the three families is a subset of its corresponding index set by construction. The empty states belong to the families by the definitions of the old families and \(\mathcal G\). The full state of family 0 is retained; the full state of family 1 follows by taking \(T=I'_1\) in (b2), and that of family 2 by taking \(R=I_2\) in (b3). This establishes the three families and the memberships needed below.

\textbf{(c) Construction of candidates for designated steps.} Next give candidate triples for the designated steps of all nonempty states. In the table below, \((J,x,D)\) denotes the corresponding old designated step, and \(e_j,P_j\) have the meanings in (b). The last column is the proposed degree-one colon; its agreement with the actual degree-one colon is verified in (d).

\textbf{Claim (c).} Every new state \(U'\) and triple \((J',x',D')\) occurring in the table satisfy, for the corresponding index direction \(i\),
\[
\begin{gathered}
U'\in\mathcal F'_i,\quad J'\in\mathcal F'_i,\quad
x'\in I'_i\setminus J',\quad U'=J'\sqcup\{x'\},\\
D'\in\mathcal F'_{i+1},\quad D'\ne\varnothing
\end{gathered}.
\]
Moreover, at least one candidate is listed for every nonempty state in each \(\mathcal F'_i\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Index direction and new state
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
New predecessor
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Added element
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Proposed colon
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(I_0:\ U\) & \(J\) & \(x\) & \(D'_0(J,x)\) \\
\(I_1:\ U\setminus\{z_0\}\) (\(x\ne z_0\)) & \(J\setminus\{z_0\}\) & \(x\) & \(D\cup\{y^*\}\) \\
\(I_2:\ U\) & \(J\) & \(x\) & \(D\) \\
\(I_2:\ R\cup\{y^*\}\) (\(R\in\mathcal D\)) & \(R\) & \(y^*\) & \(H_L\) \\
\(I_1:\ P_j(T)\) (\(j\ge1\)) & \(P_{j-1}(T)\) & \(e_j\) & \(I'_2\) \\
\end{longtable}

\emph{Proof of Claim (c).}
Row 1 comes from an old designated step in family 0, and its proposed colon \(D'_0(J,x)\) belongs to \(\mathcal T\), so by (b2) it is nonempty and belongs to the new family 1. In row 2, the new state and predecessor belong to \(\mathcal G\), and \(x\ne z_0\) ensures that the disjoint-union equality is retained. Its proposed colon is a nonempty member of the new family 2 by (b3). Row 3 retains the old states and steps, and its old degree-one colon is a nonempty member of \(\mathcal F'_0=\mathcal F_0\). In row 4, membership of the new state and predecessor follows from (b3), and membership of the proposed colon \(H_L\) follows from condition 3. Since \(\alpha\in H_L\), it is nonempty. In row 5, (b2) gives membership of both the new state and predecessor in the new family 1, and the definition makes this a one-element addition; membership of the proposed colon \(I'_2\) follows from (b1).

The nonempty states of family 0 are covered by row 1; the base states of family 1 by row 2 using (a3); and its remaining states by row 5. Old states of family 2 are covered by row 3, and the added states by row 4. Thus every nonempty state has a candidate. A state may have several candidates, but we verify all candidates below, so we may eventually choose any one.

\textbf{(d) Establishing the direct coordinate certificate.} We now verify the two remaining conditions for a direct coordinate certificate for the candidates in (c). For each \(i\), \(J'\subseteq I'_i\), and \(x'\in I'_i\setminus J'\), write the actual set of degree-one colon indices as
\[
\operatorname{Col}'_i(J',x')=
I'_{i+1}\setminus
\{w_{i+1}:w\in\mathcal S',\ w_i=x',\ w_{i+2}\notin B'_i(J')\}
\]

\textbf{Claim (d).} For every candidate \((J',x',D')\) in the table, with corresponding index direction \(i\), the following hold.
\begin{enumerate}
\item[(d1)] The candidate \(D'\) agrees with the actual set of degree-one colon indices for the extended support \(\mathcal S'\), namely
\[
\operatorname{Col}'_i(J',x')=D'.
\]
\item[(d2)] The required product-image equality holds:
\[
B'_{i+1}(D')=
\begin{cases}
 I'_i\setminus\{x'\} & (J'=\varnothing),\\
 I'_i & (J'\ne\varnothing).
\end{cases}
\]
\end{enumerate}

\emph{Proof of Claim (d).} We prove (d1) and (d2) in turn for each row of the table. Row 1 is dealt with last, since its verification of (d2) uses the product-image invariance for row 5.

\textbf{Row 2}\ (\(i=1\), \(x\ne z_0\)). The required equalities are
\[
\begin{gathered}
\operatorname{Col}'_1(J\setminus\{z_0\},x)=D\cup\{y^*\},\\
B'_2(D\cup\{y^*\})=
\begin{cases}
I'_1\setminus\{x\}&(J=\varnothing),\\
I'_1&(J\ne\varnothing).
\end{cases}
\end{gathered}
\]
By (a2), the new predecessor \(J\setminus\{z_0\}\) is empty exactly when \(J\) is empty. No new triple contains the old added element \(x\in I_1\setminus\{z_0\}\), and by (a1) the predecessor's product image remains \(B_1(J)\). Thus the old degree-one colon remains \(D\), and the new index \(y^*\) belongs to the degree-one colon, giving (d1). The old \(B_2(D)\) is \(I_1\setminus\{x\}\) for a principal step and \(I_1\) otherwise; both contain \(z_0\). Hence
\[
B'_2(D\cup\{y^*\})=B_2(D)\cup\{z_0\}\cup N=B_2(D)\cup N,
\]
giving (d2).

\textbf{Row 3}\ (\(i=2\), old states). The required equalities are
\[
\begin{gathered}
\operatorname{Col}'_2(J,x)=D,\\
B'_0(D)=
\begin{cases}
I'_2\setminus\{x\}&(J=\varnothing),\\
I'_2&(J\ne\varnothing).
\end{cases}
\end{gathered}
\]
The triples containing the old added element \(x\in I_2\) are unchanged, and the product image of the predecessor \(J\subseteq I_2\) is also unchanged. Since the degree-one colon consists of indices in \(I'_0=I_0\), we obtain (d1). Condition 4 gives \(D\cap S_L\ne\varnothing\), so
\[
B'_0(D)=B_0(D)\cup\{y^*\}.
\]
The required product-image equality of the old certificate implies (d2).

\textbf{Row 4}\ (\(i=2\), \(x'=y^*\)). The predecessor \(R\in\mathcal D\) is nonempty by (b3), so the required equalities are
\[
\operatorname{Col}'_2(R,y^*)=H_L,\qquad B'_0(H_L)=I'_2.
\]
By the argument for row 2 (or by the occurrence of every index if \(R=I_2\)), \(z_0\in B_2(R)\). Since \(R\subseteq I_2\), its image \(B'_2(R)=B_2(R)\) contains no element of \(N\). For the added element \(y^*\), the nonzero product has output \(z_0\) for index \(\alpha\) and \(z_\beta\) for index \(\beta\in L\); the products with the other indices are zero. Thus the degree-one colon is exactly \(H_L=I_0\setminus L\), giving (d1). Condition 3 gives \(B_0(H_L)=I_2\), and \(\alpha\in H_L\) gives \(B'_0(H_L)=I'_2\). This is (d2) for a nonprincipal step.

\textbf{Row 5}\ (\(i=1\), \(x'=e_j\)). The predecessor \(P_{j-1}(T)\) contains the nonempty state \(G_T\). Hence the required equalities are
\[
\operatorname{Col}'_1(P_{j-1}(T),e_j)=I'_2,\qquad B'_2(I'_2)=I'_1.
\]
To obtain (d1), first prove the following product-image invariance:
\[
B'_1(P_j(T))=B'_1(G_T)\qquad(0\le j\le |T\cap E|).
\]
Indeed, for \(T=D'_0(J,x)\), (a1) gives \(B'_1(G_T)=B_1(D)\); for \(T=I'_1\), the same reasoning gives \(B'_1(G_T)=I_0\). In the latter case the image of every added element is already contained in this base image, proving invariance. In the former case, if \(z_0\in T\), the old product image of \(z_0\) is contained in the base image by (a1). As for the newly added element \(\alpha\), the base image is \(I_0\) for a nonprincipal old step; for a principal step with \(x=\alpha\), the explicit formula in (b) gives \(z_0\notin T\); otherwise \(\alpha\in I_0\setminus\{x\}\). The unique product-image element \(\beta\) of a new index \(z_\beta\in T\) is handled similarly: in a principal step with \(x=\beta\), we have \(z_\beta\notin T\); otherwise \(\beta\) lies in the base image. Thus the entire product image of each added element is contained in the base image, proving the invariance above.

In particular, each addition in row 5 leaves the product image unchanged, so no index is excluded from the degree-one colon, giving (d1). Condition (d2) follows from the occurrence of every index in \(\mathcal S'\). For use in row 1, record explicitly the consequence for \(T=D'_0(J,x)\):
\[
B'_1(D'_0(J,x))=B_1(D).
\]

\textbf{Row 1}\ (\(i=0\)). The required equalities are
\[
\begin{gathered}
\operatorname{Col}'_0(J,x)=D'_0(J,x),\\
B'_1(D'_0(J,x))=
\begin{cases}
I'_0\setminus\{x\}&(J=\varnothing),\\
I'_0&(J\ne\varnothing).
\end{cases}
\end{gathered}
\]
Condition (d1) was already verified by the explicit formula for the degree-one colon in (b). The product-image invariance proved for row 5 and \(I'_0=I_0\) give equality of the old and new required product images, proving (d2).

This establishes (d1) and (d2) for all candidates. By (b1), Claim (c), and Claim (d), all the conditions of a direct coordinate certificate in Section 7.1 hold. Choosing one of the listed candidates as the designated step of each nonempty state therefore gives a direct coordinate certificate. This proves conclusion (2).

\textbf{(e) Preservation of the bridge conditions.} Finally, verify that the certificate constructed in (d) can be used for the next bridge extension.

\textbf{Claim (e).} For the new certificate obtained by choosing any listed candidate as the designated step of each nonempty state, all four bridge conditions for \(\alpha,z_\gamma,L'\) hold for every \(z_\gamma\in N\) and every \(L'\in\mathcal L\).

\emph{Proof of Claim (e).} Fix arbitrary \(z_\gamma\in N\) and \(L'\in\mathcal L\), and verify the four conditions in order.

\emph{Condition 1.} The only first component of a triple incident with \(z_\gamma\) is \(\gamma\ne\alpha\).

\emph{Condition 2.} Only a candidate in row 5 can add \(z_\gamma\), and the product-image invariance proved for row 5 in (d) gives this condition.

\emph{Condition 3.} The set \(H_{L'}\) belongs to the old family \(\mathcal F_0=\mathcal F'_0\), with \(B_0(H_{L'})=I_2\) by the old condition 3. Since \(\alpha\in H_{L'}\), we obtain \(B'_0(H_{L'})=I'_2\).

\emph{Condition 4.} The designated-step candidates for the new family 2 lie in row 3 or row 4. The degree-one colon in row 3 is the old degree-one colon, so satisfies the old condition 4. The degree-one colon in row 4 is \(H_L\), and \(\alpha\in H_L\cap S_{L'}\) gives this condition.

These verifications hold for all candidates, independently of the choices for duplicate states. A single new certificate thus satisfies the four conditions simultaneously for every \(z_\gamma\in N\) and every \(L'\in\mathcal L\). This proves conclusion (3). Induction therefore permits arbitrarily many extensions while retaining the same family of admissible sets \(\mathcal L\).\hfill\ensuremath{\square}

\Needspace{16\baselineskip}\subsection*{7.3. Five initial examples}\label{ux4e94ux3064ux306eux958bux59cbux4f8b}

The existing certificates retain the index names $(X,Z,Y)$, corresponding to the general notation $(I_0,I_1,I_2)=(X,Z,Y)$. Lemma 2.4 permits reordering of the type as needed.

The supports and all designated steps are specified in \nolinkurl{certificates/bridge_direct.json}. Each nonempty state is recorded as $(i,U,J,x,D)$. The empty state is implicitly included in every family. The script \nolinkurl{verifier/verify_bridge.py} performs no search: it directly checks the above set equalities and the four conditions. The argument does not require the search used to generate the certificates to be exhaustive. Verifying the equalities and membership conditions of each initial certificate establishes the hypotheses of \hyperref[stmt:5.2]{Proposition 5.2} and Proposition 7.1.

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Cyclic order $(X,Z,Y)$ & Nonempty states in $X,Z,Y$ & $(\alpha,z_0)$ & Admissible $L$ \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(3,6,5) & 5,7,7 & $(0,2)$ & \{2\} \\
(3,7,5) & 6,12,6 & $(2,3)$ & \{1\}, \{0,1\} \\
(4,8,4) & 9,21,9 & $(0,0)$ & \{1,3\} \\
(4,7,4) & 8,9,7 & $(0,3)$ & \{1,2\} \\
(5,9,4) & 12,16,10 & $(4,6)$ & \{0,2,3\} \\
\end{longtable}

Indices start at zero, and the last column lists the members of the family of admissible sets. In total, we use 144 nonempty states, five specified bridge pairs $(\alpha,z_0)$, and six admissible sets. We make no claim that the numbers of states are minimal.

For example, in the first initial example take $\alpha=0,z_0=2,L=\{2\}$ and add $(0,2,5),(2,6,5)$ to the old support. The type in traversal order changes as $(3,6,5)\mapsto(3,7,6)$; the next bridge is 6, while $\alpha$ and the family of admissible sets remain unchanged.

In general, for an initial type $(n_0,n_1,n_2)$ in traversal order and a sequence $L_1,\ldots,L_m\in\mathcal L$, the type after $m$ bridge extensions is
\[\left(n_0,\ n_1+\sum_{j=1}^m|L_j|,\ n_2+m\right).\]
Section 9 uses this formula to obtain the required types.

\phantomsection\label{stmt:7.2}\textbf{Corollary 7.2.} For every type obtained from the five initial examples by any finite number of extensions as specified in Section 9, there exists a single integer-coefficient homogeneous cubic potential with all support coefficients equal to 1 that is Ginzburg regular after extension of scalars to every field.

\emph{Proof.} The finite certificates of the initial examples satisfy the hypotheses of \hyperref[stmt:5.2]{Proposition 5.2} and \hyperref[stmt:7.1]{Proposition 7.1}. Apply \hyperref[stmt:7.1]{Proposition 7.1} the required number of times. Since all coefficients are 1, the same certificates are valid over every field.\hfill\ensuremath{\square}

\section*{8. Two boundary examples}\label{ux4e8cux3064ux306eux5883ux754cux4f8b}
\addcontentsline{toc}{section}{8. Two boundary examples}

\subsection*{8.1. Type (3,4,5)}\label{ux578b}

Here we give an explicit example over the integers. Unlike Section 7, we do not restrict the families to coordinate subspaces, but apply \hyperref[stmt:5.2]{Proposition 5.2} directly to families of general subspaces specified by integer coordinates.

\phantomsection\label{stmt:8.1}\textbf{Theorem 8.1.} The following 15-term integer-coefficient potential on \(Q(3,4,5)\) is Ginzburg regular after extension of scalars to any field \(k\).

\[
\begin{aligned}
W={}&(z_3y_1-z_3y_2-z_4y_2+z_1y_3+z_2y_3)x_0\\
 &+(z_0y_0+z_2y_1+z_3y_1+z_1y_2+z_1y_3)x_1\\
 &+(z_2y_0+z_4y_0+z_2y_1+z_1y_2+z_4y_2)x_2.
\end{aligned}
\] After extension of scalars to any commutative ring \(R\), the same integer-coefficient potential \(W\) also has vanishing negative Ginzburg cohomology and finite free \(R\)-modules as degree-zero cohomology in each weight.

\emph{Proof.} Take the multiplication table of the opposite algebra \(F\) of Section 5.1 in cyclic order \((X,Y,Z)\). We verify the finite conditions of \hyperref[stmt:5.2]{Proposition 5.2} by the following rank checks over the integers.

\noindent\textbf{(a) Transfer of ranks and inclusions to arbitrary fields.} The vectors in the certificate \nolinkurl{certificates/345_signed.json} have integer coordinates. A unit minor means a minor with determinant $\pm1$. Let $A$ be an integer matrix of rank $r$ over $\mathbb Q$, and suppose that some $r\times r$ minor is $\pm1$. All minors of size $r+1$ vanish over the integers, whereas the same unit minor remains nonzero over every field. Hence the rank is $r$ over every field. If $r=0$, all entries are zero. In particular, the basis property for the subspaces, the ranks of the product images, and the rank of the matrix obtained by adjoining $a$ to the rows representing $J$ are preserved. Since the last rank equals \(\dim U=\dim J+1\) over every field, the rows representing $J$ together with $a$ are linearly independent over every field, and hence \(a\notin J\) over every field. In particular, if \(J=0\), then \(a\ne0\) over every field, and \(a^\perp\) in condition 3 is a hyperplane.

For integer matrices \(A,B\) with the same number of columns, write \(\operatorname{Row}_k(A),\operatorname{Row}_k(B)\) for their row spaces over a field \(k\). If \(\operatorname{Row}_{\mathbb Q}(B)\subseteq\operatorname{Row}_{\mathbb Q}(A)\) and the rank of \(A\) is constant over all fields, then \(\operatorname{Row}_k(B)\subseteq\operatorname{Row}_k(A)\) for every field \(k\). Indeed,
\[
 \operatorname{rank}_{\mathbb Q}\binom{A}{B}=\operatorname{rank}_{\mathbb Q}A=r,
\]
so all minors of size \(r+1\) of the stacked matrix vanish over the integers. Hence
\[
 r=\operatorname{rank}_k A\leq\operatorname{rank}_k\binom{A}{B}\leq r,
\]
which gives the inclusion. The orthogonality conditions for the evaluation pairing are checked directly by verifying that the corresponding integer dot products vanish.

\noindent\textbf{(b) Verification of the finite conditions.} The verifier \nolinkurl{verifier/verify_345.py}, which uses only the Python standard library, checks the full spaces in the three families, the bases of the subspaces and the ranks of their product images, the rank and inclusion conditions for \(U=J\oplus ka\), the dimension and inclusion conditions of condition 2, and the dimension and orthogonality conditions of condition 3. The three families have sizes \(9,12,13\), including the zero subspaces. The basis and product-image generator matrices for these 34 family members and the matrices obtained by adjoining \(a\) to a basis of \(J\) at the 31 steps give \(2\cdot34+31=99\) matrices. The verifier computes their ranks over \(\mathbb Q\) and, for each positive rank, checks the existence of a unit minor of maximal rank. This verifies all 31 steps. These checks guarantee the same rank conditions over every field. A supplementary computation using an independent implementation of Smith normal form is preserved in the research records, but is not included in the distributed files and is not needed for the proof in this paper. The proof requires only the verification using unit minors. The equality of the 15 displayed terms with the input tensor is also checked by \nolinkurl{verifier/check_article_inputs.py}, as described in Section 10.

\noindent\textbf{(c) Regularity and extension to arbitrary commutative rings.} By the conditions of \hyperref[stmt:5.2]{Proposition 5.2}, \(F\) is Koszul over every field, so \hyperref[stmt:5.1]{Proposition 5.1} implies that \(W\) is Ginzburg regular. For extension to arbitrary commutative rings, apply \hyperref[stmt:5.4]{Proposition 5.4}. The Ginzburg complex in each fixed weight is a complex of finite free abelian groups; the result follows by splitting off contractible two-term complexes using Smith normal form, starting in the lowest degree.\hfill\ensuremath{\square}

\subsection*{8.2. Type (3,4,6)}\label{ux578b-1}

\phantomsection\label{stmt:8.2}\textbf{Theorem 8.2.} The following 11-term integer-coefficient potential on \(Q(3,4,6)\) is Ginzburg regular after extension of scalars to any field \(k\).

\[\begin{aligned}
W={}&(z_0y_1+z_1y_2+z_2y_3)x_0\\
&+(z_3y_0+z_1y_1+z_2y_2+z_4y_3)x_1\\
&+(z_4y_0+z_3y_1+z_5y_2+z_0y_3)x_2.
\end{aligned}\] After extension of scalars to any commutative ring \(R\), the same integer-coefficient potential \(W\) also has vanishing negative Ginzburg cohomology and finite free \(R\)-modules as degree-zero cohomology in each weight.

\emph{Proof.} We use the accompanying certificate \nolinkurl{certificates/id204.json}. Compare paths first by length and, for equal lengths, lexicographically from the left end of the product notation (the terminal end of the path). Section 6.1 compares from the right end of the product notation (the initial end of the path), but both orders are compatible with path multiplication on both sides. The increasing order of the arrows is

\texttt{x0\ z0\ y1\ x2\ z5\ z2\ z4\ y2\ x1\ z3\ y0\ z1\ y3}

The verifier \nolinkurl{verifier/verify_id204.py} performs the following finite checks.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Relation ideal.} The cyclic derivatives with respect to the 13 arrows are computed directly. The first 13 of the 29 rules are unit multiples of these derivatives. The remaining 16 rules are verified as integer linear combinations of previously established rules multiplied by paths on either side. Thus the ideal generated by all the rules is precisely the Jacobian ideal. Their leading coefficients are $\pm1$, and the signs are normalized to make the rules monic.
\item
  \textbf{Normal-word basis.} The length-first, left-to-right lexicographic term order is a well-order compatible with multiplication by paths on both sides. Each rewriting strictly decreases the order. All overlap and inclusion ambiguities are enumerated, and the critical differences are reduced to zero over the integers. Rewritings at disjoint positions commute. Since each rule preserves endpoints, the Diamond lemma for the linearized path category (\cite[Thm. 1.2, \S~9.4]{D}) gives a basis of normal words over the integers. The same rules are monic and all critical pairs are resolvable over any field, so they give a normal-word basis over every field as well.
\item
  \textbf{Finite automaton.} In the DFA (deterministic finite automaton), paths are represented by arrow sequences in traversal order. A state consists of the current vertex and the longest suffix of the sequence read so far that is a proper prefix of the arrow sequence of a forbidden word. When an arrow is appended at the terminal vertex, a new forbidden word can occur only at the end of the sequence, and the part preceding the new arrow is contained in the recorded suffix. Hence the transitions count normal words exactly. All 36 states reachable from the three initial states (one per starting vertex) are enumerated.
\item
  \textbf{Hilbert matrix in all degrees.} Number the 36 DFA states \(q_1,\ldots,q_{36}\). The entry \(T_{\alpha\beta}\) of the transition matrix \(T\in M_{36}(\mathbb Z_{\geq0})\) is the number of arrows inducing a transition from \(q_\alpha\) to \(q_\beta\). The entry \(S_{i\alpha}\) of the initial-state matrix \(S\in M_{3,36}(\mathbb Z)\) is 1 if \(q_\alpha\) is the initial state at vertex \(i\) (with empty suffix), and 0 otherwise. The entry \(B_{\alpha j}\) of the terminal-vertex selection matrix \(B\in M_{36,3}(\mathbb Z)\) is 1 if the current vertex of \(q_\alpha\) is \(j\), and 0 otherwise. Thus the matrix counting normal words of length \(n\) by endpoints is \(N_n=ST^nB\).

  On the other hand, the coefficients \(H_n\) of the inverse of \(D(t)=I-Mt+M^{\mathsf T}t^2-It^3\) satisfy \(H_0=I,\ H_{-1}=H_{-2}=0\) and, for \(n\geq1\),
  \[
    H_n=H_{n-1}M-H_{n-2}M^{\mathsf T}+H_{n-3}
  \]
  (negative indices are zero). Writing \(h_n^{(i)}\) for the \(i\)-th row of \(H_n\), the nine-component row vector \((h_n^{(i)},h_{n-1}^{(i)},h_{n-2}^{(i)})\) advances to the next state by right multiplication by
  \[
    L=\begin{pmatrix}
          M&I&0\\
          -M^{\mathsf T}&0&I\\
          I&0&0
       \end{pmatrix}\in M_9(\mathbb Z),
  \]
  with \(3\times3\) blocks. Put \(S'=(I\ \ 0\ \ 0)\) and \(B'=\begin{pmatrix}I\\0\\0\end{pmatrix}\). Then \(H_n=S'L^nB'\), and the difference is
  \[
    N_n-H_n=(S\ \ S')
    \begin{pmatrix}T&0\\0&L\end{pmatrix}^{n}
    \binom{B}{-B'}.
  \]
  Applying the Cayley--Hamilton theorem to this \(45\times45\) block diagonal matrix, each entry of the difference satisfies a homogeneous linear recurrence of order 45, so if the first 45 terms vanish, all terms vanish. The verifier compares exact integers for all nine endpoint pairs and \(n=0,\ldots,44\). Hence \(N_n=H_n\) in every degree, not merely by empirical extrapolation from the finite range checked.
\item
  \textbf{Vanishing annihilator.} Every reachable state admits an extension at the terminal vertex. Choose the largest word \(p\) in the normal-word expansion of a nonzero homogeneous element, and choose an arrow \(u\) such that \(up\) is normal. Left multiplication of the other words gives smaller words in the term order (or zero if the paths are not composable), and subsequent reductions decrease the order further. Consequently, under left multiplication by \(u\), the coefficient of \(up\) cannot cancel. Hence \(K=\{a\in A:Va=0\}=0\).
\item
  \textbf{Conciseness.} Every arrow occurs, and each projection of the support onto two factors is injective. Hence the cyclic derivatives in the same direction have pairwise disjoint nonempty supports and are linearly independent over every field. The three flattenings are therefore injective.
\end{enumerate}

\noindent\textbf{Conclusion.} Since the full Hilbert matrix is \(D(t)^{-1}\) and the left-multiplication annihilator \(K\) is zero, the Euler identity implies that the standard potential complex is exact. By \hyperref[stmt:5.3]{Proposition 5.3} and Proposition 5.1, the negative Ginzburg cohomology vanishes in every degree. The extension of this integer-coefficient example to arbitrary commutative rings follows from \hyperref[stmt:5.4]{Proposition 5.4}.

\hfill\ensuremath{\square}

\section*{9. Proof of the main theorem}\label{ux4e3bux5b9aux7406ux306eux8a3cux660e}
\addcontentsline{toc}{section}{9. Proof of the main theorem}

The implications $(4)\Rightarrow(2)\Rightarrow(1)$ of \hyperref[stmt:1.1]{Theorem 1.1} are immediate. For $(1)\Rightarrow(3)$, apply \hyperref[stmt:3.1]{Proposition 3.1} and \hyperref[stmt:4.5]{Corollary 4.5} to the field \(k\) in (1). It remains to prove $(3)\Rightarrow(4)$. By \hyperref[stmt:3.3]{Lemma 3.3}, we pass to a reduced type.

\noindent\textbf{(a) Coverage of reduced types.} First partition all reduced types satisfying \(3\leq a\leq b\leq c\) and \(2c\leq ab\) into the following disjoint cases. For fixed \(a,b\), compare the reduced range \(b\leq c\leq\lfloor ab/2\rfloor\) with the upper bound \(c\leq(a-2)(b-2)+2\) for the PBW construction of Section 6, denoted by PBW in the table. The excluded type with \(C=-2\) is also listed in the last row; the constructions cover all other cases.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Construction
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(a\geq6\) & PBW (\(((a-4)(b-4)-4)/2\geq0\)) \\
\(a=5,\ c\leq3b-4\) & PBW \\
\(a=5,\ c>3b-4\) & Only $(5,5,12)$ and $(5,6,15)$: extend the fifth initial example by bridge extension once and twice, respectively \\
\(a=4,\ c\leq2b-2\) & PBW \\
\(a=4,\ c=2b-1,2b\) & $b-4$ extensions of the fourth and third initial examples, respectively \\
\(a=3,\ c=b\) & PBW \\
\(a=3,\ b\geq5,\ c>b\) & Put $d=c-b$. If $d=1$: $b-5$ extensions of the first initial example. If $d\geq2$: $d-2$ bridge extensions with $|L|=2$ and $b-d-3$ bridge extensions with $|L|=1$ of the second initial example \\
\(a=3,\ b=4,\ c=5,6\) & \hyperref[stmt:8.1]{Theorem 8.1} and Theorem 8.2 \\
\(a=b=3,\ c=4\) & \(C=-2\), excluded \\
\end{longtable}

For \(a=5,b\geq7\) we have \(\lfloor5b/2\rfloor\leq3b-4\). The remaining cases with \(a=5,b=5,6\) are the two in the table. As for the numbers of bridge extensions, \(d\leq\lfloor b/2\rfloor\) and \(b\geq5\) imply \(b-d-3\geq0\). The initial examples are numbered in the order of the table in Section 7.3, and the numbers of extensions count applications of bridge extension (zero applications give the initial example itself). The initial examples have the cyclic orders given in Section 7.3, and each extension induces \((|X|,|Z|,|Y|)\mapsto(|X|,|Z|+|L|,|Y|+1)\). For instance, if \(a=3,d\geq2\), starting from the second initial example \((3,7,5)\) and performing \(d-2\) bridge extensions with \(|L|=2\) and \(b-d-3\) bridge extensions with \(|L|=1\) gives \((3,b+d,b)\). The other bridge rows of the table follow from the same formula. The bridge rows follow from \hyperref[stmt:7.1]{Proposition 7.1} and \hyperref[stmt:7.2]{Corollary 7.2}, the PBW rows from \hyperref[stmt:6.2]{Theorem 6.2}, and the rows for (3,4,5) and (3,4,6) from \hyperref[stmt:8.1]{Theorem 8.1} and Theorem 8.2. Each construction yields a single integer-coefficient potential for its type that is Ginzburg regular after extension of scalars to any field. \par\noindent\textbf{(b) Return to the original type and base change.} Follow the descent path of Lemma 3.3 in reverse order, applying the preservation of integer-coefficient examples in \hyperref[stmt:3.2]{Proposition 3.2} at each mutation and \hyperref[stmt:2.4]{Lemma 2.4} at each permutation. This gives a single integer-coefficient potential on the original type that is regular after extension of scalars to every field. Finally apply \hyperref[stmt:5.4]{Proposition 5.4} to the integer complex in each fixed weight to obtain (4). This proves the equivalence.\hfill\ensuremath{\square}

\section*{10. Certificates and reproducibility}\label{ux8a3cux660eux66f8ux3068ux518dux73feux65b9ux6cd5}
\addcontentsline{toc}{section}{10. Certificates and reproducibility}

The finite computations in this paper use the following three JSON files as input. We distinguish the verification of these finite inputs from the application of the general mathematical arguments in the paper. In the certificates, a path \(u_m\cdots u_1\) is encoded by the arrow sequence \((u_1,\ldots,u_m)\) in traversal order. Extending the sequence at its terminal vertex corresponds to left multiplication in the path algebra. For the term orders, Section 6 compares arrow sequences lexicographically from the beginning, whereas Section 8.2 compares them from the end. Coefficient tensors are stored in the index order for the respective arrow spaces, independently of the notation for path products. The support indices are ordered as \((X,Z,Y)\) in Section 7 and \((X,Y,Z)\) in Section 8. The inputs are included in the distribution accompanying the paper. The public repository for the certificates and verification scripts is \url{https://github.com/nonyan/triangular-ginzburg-classification}; the three finite inputs used in this paper are identical to those in its fixed release \texttt{v1.0-ja}. The verification instructions below refer to the accompanying distribution of this paper, with updated bilingual manuscripts and manuscript-consistency checkers.

{\small
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3800}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3100}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3100}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
File
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verifier
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Finite checks required for the proof
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\filepath{certificates/345_signed.json} & \filepath{verifier/verify_345.py} & 31 subspace steps; 99 rank conditions in all characteristics \\
\filepath{certificates/bridge_direct.json} & \filepath{verifier/verify_bridge.py} & Five initial examples; direct set equalities for 144 steps; five bridge pairs and six admissible sets \\
\filepath{certificates/id204.json} & \filepath{verifier/verify_id204.py} & Ideal membership and monicity of 29 rules; 47 overlaps and no inclusions; normal-word counts with 36 states; 45 coefficients for each of nine endpoint pairs; extension from every state \\
\end{longtable}
}

The following SHA-256 digests (hashes of the original byte sequences) identify the JSON certificates used in the proof. Before running the verification scripts, check that the distributed files have these digests. Matching hashes identify the version of the files; they do not replace mathematical verification.

\begin{itemize}
\tightlist
\item
  \filepath{345_signed.json}: \par \nolinkurl{53ba5d4f2e0e9fa9217ca19ca7e89aa94c380970e0bcc5293202b3ea4d0dff85}
\item
  \filepath{bridge_direct.json}: \par \nolinkurl{9cafc3adedc6501da6a7873a5af7c0f9e65d555f0100a03db1db39800a3cbad6}
\item
  \filepath{id204.json}: \par \nolinkurl{929ba53a3e7f739fffacadbbdf0028883daf8cad503b273ef6d11c87e7546374}
\end{itemize}

The scripts require only the Python standard library (Python 3.11 or later). Run the following commands from the root of the distribution. The first command is a supplementary check: it verifies that the coefficients of the boundary examples displayed in both the Japanese and English manuscripts (the original TeX sources) agree with the certificates, and it independently counts the dimensions of the weight-five complex for type (3,3,4). The second command checks the displayed boundary examples in both languages using a separate parser. These first two commands provide manuscript-consistency and supplementary checks; the last three are the principal checks of the respective finite certificates.

\begin{samepage}
\begin{verbatim}
python3 verifier/check_article_inputs.py
python3 verifier/check_tex_inputs.py
python3 verifier/verify_345.py
python3 verifier/verify_bridge.py
python3 verifier/verify_id204.py
\end{verbatim}
\end{samepage}

The conclusions in arbitrary characteristic follow from monic rules over the integers, unit minors, and equalities of coordinate sets. The conclusions in all degrees follow from \hyperref[stmt:5.1]{Propositions 5.1}--5.4, the Diamond lemma, the Cayley--Hamilton theorem, and the inductive proof of bridge extension. Checks over a selection of finite fields or computations truncated at a fixed path length do not by themselves establish regularity.

Supplementary checks are provided in \filepath{verifier/check_334.py}, \filepathu{verifier/check_common_homology.py}, \filepath{verifier/check_pbw.py}, and \filepath{verifier/check_coverage.py}. Matrix computations over finite fields for type (3,3,4), finite comparisons of bar signs, finite-range checks of the general PBW constructions, and finite searches over numerical types are not assumptions of the general proofs. Tests that reject corrupted inputs are provided in \filepath{verifier/test_345.py}, \filepath{verifier/test_bridge.py}, and \filepath{verifier/test_verifier.py}. Do not disable assertions by using Python's optimization options. Local modules are imported by explicitly specifying the directory containing the scripts, so Python's safe-path mode is also supported. For execution results and version identification, see \filepath{docs/REPRODUCE_en.md}.

\section*{Use of Generative AI}
\addcontentsline{toc}{section}{Use of Generative AI}
This research began with advice from the author's academic supervisor. Generative AI was involved from the initial formation of conjectures and partial results. The author repeatedly instructed ChatGPT (OpenAI, GPT-6.2 Thinking) to carry out the research. The first proof of the existence classification over algebraically closed fields of characteristic zero was obtained in this process. The principal mathematical arguments and proofs, the computational certificates and verification scripts, and the manuscript of this paper were produced primarily by generative AI. The proof for the (3,4,6) case in the present manuscript uses the results of independent research conducted by GPT-6.2 Astra.

Claude (Anthropic, Opus 5.5) was used to investigate alternative proofs, to conduct independent AI reviews of the mathematical arguments, and to perform finite checks using independent implementations. Revisions and further checks were carried out in response to the findings.

With the assistance of generative AI, the author read the mathematical arguments and proofs throughout the Japanese manuscript, examined the definitions, hypotheses, structure of the arguments, and relationship to prior work, and considered necessary revisions. However, the author has not completed an independent verification of every detail of every proof. The English version was prepared from the Japanese version using generative AI, and consistency between the two versions was also checked using generative AI.

The corresponding Japanese version of this paper is available at:
\url{https://github.com/nonyan/triangular-ginzburg-classification/blob/v1.3.1/paper/article_ja.pdf}.

The author also examined how the operations of the three principal verifiers and the two manuscript-consistency checkers correspond to the mathematical conditions in the paper. The code review included comparisons with independent implementations and tests of rejection of corrupted inputs. The certificates and verification scripts are available in the public repository (see Section 10).

The author takes full responsibility for the content of this paper.

\section*{Lean Formalization}
\addcontentsline{toc}{section}{Lean Formalization}
A theorem corresponding to the main theorem of this paper has been formally proved in Lean. Generative AI was also used extensively in developing this formalization. Its source code is publicly available in the following repository:

\url{https://github.com/nonyan/triangular-ginzburg-lean-formalization}

With the assistance of generative AI (Claude), the author has checked that the statement of the main theorem formalized in Lean is equivalent to that of Theorem 1.1. This comparison included the differences in the conventions for path multiplication and the signs of the Ginzburg differential, the form of quantification, and universe levels. The comparison itself was not formalized in Lean. The author also examined the correspondence between the main theorems used in the formal proof and the corresponding statements in the present manuscript.

The distributed source code is fixed at commit \nolinkurl{18c321108c47ee960805d9f1506d997535602e68}. A reproduction run using Lean sources, pinned dependencies, and verification scripts identical to those in the distribution successfully completed a build with Lean 4.35.0 and an axiom-dependency audit, confirming that the main theorem \nolinkurl{TriangularGinzburg.classification} depends only on \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

Parts of the formalized proof follow different proof methods from those in the present manuscript. Thus, the formalization provides formal verification of the mathematical content of the main theorem, not a formalization of every proof presented in the current paper.

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
I am deeply grateful to my academic supervisor, Kazushi Ueda, for the advice that initiated this research and for the substantial support I received throughout its development.

\begingroup
\renewcommand{\refname}{References}
\small
\setlength{\baselineskip}{0.94\baselineskip}
\apptocmd{\thebibliography}{%
  \label{ux53c2ux8003ux6587ux732eux4f5cux696dux7a3f}%
  \addcontentsline{toc}{section}{\refname}%
}{}{\PackageError{references}{Could not add bibliography to the table of contents}{}}
\bibliographystyle{amsalpha}
\bibliography{references}
\endgroup

\end{document}